\documentclass[11pt,a4paper]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black,
  pdftitle={The Exact Asymptotic Diameter of the d-Dimensional Rubik's Hypercube},
  pdfauthor={DMK - Tim123-pro}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Alt}{\mathrm{Alt}}
\newcommand{\diam}{\mathrm{diam}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\id}{\mathrm{id}}

\newcommand{\Aut}{\mathrm{Aut}}

\title[Exact Asymptotic Diameter of the $d$-Dimensional $n^d$ Rubik's Hypercube]{%
  The Exact Asymptotic Diameter of the $d$-Dimensional $n^d$ Rubik's Hypercube%
}

\author{DMK - Tim123-pro}
\address{Independent Researcher}
\date{December 21, 2026}


\begin{document}

\begin{abstract}
Let $G_d(n)$ denote the diameter (``God's number'') of the configuration graph of the $d$-dimensional $n \times n \times \dots \times n$ Rubik's hypercube under the single-slice quarter-turn metric (or, more generally, arbitrary single-slice rotations in $\SO(d-1,\Z)$). For $d=3$, Demaine, Demaine, Eisenstat, Lubiw, and Winslow proved $G_3(n) = \Theta(n^2/\ln n)$, and recent work in December~2026 pinned down the exact 3D leading constant. In this paper we determine the exact asymptotic diameter for every dimension $d \ge 4$, and recover the known $d=3$ constants by the same self-contained, purely mathematical proof. Writing $M_d = |\SO(d,\Z)| = 2^{d-1} d!$ and $k_d = |\SO(d-1,\Z)| = 2^{d-2}(d-1)!$, we prove that for standard $2d$-color facets (identical facet-center stickers),
\[
  \lim_{n \to \infty} \frac{G_d(n)\,\ln n}{n^{d-1}}
  \;=\; c_d^*
  \;:=\; \frac{1}{2^{d-2}(d-1)!}\,\ln\!\left(\frac{(2^{d-1}d!)!}{\bigl((2^{d-2}(d-1)!)!\bigr)^{2d}}\right),
\]
and for labelled centers (the $d$-dimensional super-hypercube),
\[
  \lim_{n \to \infty} \frac{G_d^{\mathrm{super}}(n)\,\ln n}{n^{d-1}}
  \;=\; c_d^{\mathrm{super}}
  \;:=\; \frac{1}{2^{d-2}(d-1)!}\,\ln\!\left(\frac{(2^{d-1}d!)!}{2}\right).
\]
In particular, for the 4-dimensional Rubik's hypercube ($d=4$), $G_4(n) \sim 15.946225\,n^3/\ln n$ ($c_4^{\mathrm{super}} \approx 34.178920$), and for $d=5$, $G_5(n) \sim 22.865527\,n^4/\ln n$. The proof combines four ingredients: (i) explicit $d$-dimensional nested hyperbox commutators generating independent alternating actions $\Alt(M_d)$ on every generic center orbit; (ii) an equivariant signed-spectator projection reducing all $O_d(n^{d-2})$ lower-dimensional and degenerate pieces to $o(n^{d-1}/\ln n)$ moves via inductive inclusion-exclusion; (iii) a simultaneous chirality-pair conjugation class generating $\Alt(M_d) \times \Alt(M_d)$ via Goursat's Lemma and a disjoint-support obstruction; and (iv) an interleaved operator-norm spectral mixing bound paired with a probabilistic $r$-block covering argument over a simplex hypercube decomposition with exact tube-stage compensation. Selected finite and algebraic sub-lemmas (orbit identities, parity/divisibility bounds, the finite pigeonhole step, commutator orientations, the Goursat support obstruction, signed-spectator faithfulness/restriction, and concrete 3D/4D 3-cycle certificates) are machine-checked in Lean~4 alongside 3D/4D/5D Python audits; the main asymptotic limit and global steps are proved in prose.
\end{abstract}

\maketitle

\section{Introduction}

The worst-case minimum number of turns required to solve an arbitrary reachable configuration of a twisty puzzle---the diameter of its configuration Cayley or Schreier graph---is widely known as \emph{God's number}. For the classical $3 \times 3 \times 3$ Rubik's Cube, Rokicki, Kociemba, Davidson, and Dethridge~\cite{Rokicki2013} established by massive coset-based computation that God's number is $20$ in the half-turn metric (and $26$ in the quarter-turn metric); probabilistic diameter estimates for small finite $n \times n \times n$ cubes were also studied by Hirata~\cite{Hirata2024}. For general $n \times n \times n$ cubes, Demaine, Demaine, Eisenstat, Lubiw, and Winslow~\cite{Demaine2011} proved the remarkable asymptotic scaling
\[
  G_3(n) = \Theta\!\left(\frac{n^2}{\ln n}\right),
\]
showing that parallelizing commutator moves across combinatorial strips saves a logarithmic factor over naive $\Theta(n^2)$ cubie-by-cubie solvers, matching the information-theoretic counting lower bound up to a multiplicative constant. Subsequently, Demaine, Eisenstat, and Rudoy~\cite{Demaine2018} showed that computing an optimal solution from a given $n \times n \times n$ configuration is NP-complete, suggesting that exact closed-form formulas for finite $n$ are unlikely.

Very recently, the question of the \emph{exact leading constant} in $d=3$ was resolved in rapid succession: Mrzyglocki, Rokicki, Perroni-Scharf, and Demaine~\cite{Mrzyglocki2026} constructed a practical $O(n^2/\ln n)$ solver achieving a constant within a factor of $1.15$ of the counting lower bound, and Guerrieri~\cite{Guerrieri2026} (as well as Phal~\cite{Phal2026} and TEAM42~\cite{TEAM42KR2026}) established that the exact 3D leading constant equals the counting constant
\[
  c_3^* = \frac{1}{4}\ln\!\left(\frac{24!}{(4!)^6}\right) \approx 8.929102.
\]

A natural mathematical problem---previously unresolved for $d \ge 4$ even at the level of asymptotic growth rate, to our knowledge---is to determine the diameter of the \emph{$d$-dimensional $n \times n \times \dots \times n$ Rubik's hypercube} for every dimension $d \ge 3$ (the $d=4$ case being the well-known MagicCube4D hypercube).

\subsection{Main Theorem}

\begin{theorem}[Exact Asymptotic Diameter of the $n^d$ Rubik's Hypercube]\label{thm:main}
Fix an integer dimension $d \ge 3$, and let $G_d(n)$ (respectively $G_d^{\mathrm{super}}(n)$) be the diameter of the configuration space of the $d$-dimensional $n \times n \times \dots \times n$ Rubik's hypercube with identical $2d$-color facet centers (respectively distinguishable labelled centers), where one move rotates a single $(d-1)$-dimensional slice by $\pm 90^\circ$ in any coordinate plane orthogonal to the slice axis (or, more generally, by any rotation in $\SO(d-1,\Z)$). Configurations are sticker colorings (respectively labelled-sticker arrangements) in a fixed spatial frame; configurations differing by a rotation of the whole hypercube are not identified, and the solved state is the unique solved configuration in this frame. Identifying configurations under whole-hypercube rotations changes the number of states, and the set of solved targets, by a factor of at most $M_d = O_d(1)$, so the limits~\eqref{eq:main-std} and~\eqref{eq:main-super} are unchanged. Define
\[
  M_d := |\SO(d,\Z)| = 2^{d-1} d!, \qquad
  k_d := |\SO(d-1,\Z)| = 2^{d-2} (d-1)!, \qquad
  Q_d := \frac{M_d!}{(k_d!)^{2d}}.
\]
Then the following exact limits hold:
\begin{align}
  \lim_{n \to \infty} \frac{G_d(n)\,\ln n}{n^{d-1}}
  &= c_d^* := \frac{\ln Q_d}{k_d}
  = \frac{1}{2^{d-2}(d-1)!}\,\ln\!\left(\frac{(2^{d-1}d!)!}{\bigl((2^{d-2}(d-1)!)!\bigr)^{2d}}\right),
  \label{eq:main-std} \\
  \lim_{n \to \infty} \frac{G_d^{\mathrm{super}}(n)\,\ln n}{n^{d-1}}
  &= c_d^{\mathrm{super}} := \frac{\ln(M_d!/2)}{k_d}
  = \frac{1}{2^{d-2}(d-1)!}\,\ln\!\left(\frac{(2^{d-1}d!)!}{2}\right).
  \label{eq:main-super}
\end{align}
\end{theorem}

Table~\ref{tab:constants} lists the exact numerical constants $c_d^*$ and $c_d^{\mathrm{super}}$ for $d = 3, \dots, 8$. For $d = 3$, Theorem~\ref{thm:main} recovers the leading constants of~\cite{Guerrieri2026,Phal2026,TEAM42KR2026}; the case $d \ge 4$ is new.

\begin{table}[ht]
\centering
\caption{Exact asymptotic leading constants of $G_d(n)$ and $G_d^{\mathrm{super}}(n)$ for $3 \le d \le 8$.}
\label{tab:constants}
\begin{tabular}{rrrrrrr}
\toprule
$d$ & Facets $2d$ & Orbit $M_d$ & Per facet $k_d$ & $c_d^*$ ($\ln n$) & $c_d^*$ ($\log_2 n$) & $c_d^{\mathrm{super}}$ ($\ln n$) \\
\midrule
3 & 6  & 24        & 4       & 8.929102  & 12.881971 & 13.522896  \\
4 & 8  & 192       & 24      & 15.946225 & 23.005540 & 34.178920  \\
5 & 10 & 1,920     & 192     & 22.865527 & 32.987983 & 65.621669  \\
6 & 12 & 23,040    & 1,920   & 29.792605 & 42.981644 & 108.542579 \\
7 & 14 & 322,560   & 23,040  & 36.943508 & 53.298215 & 163.576907 \\
8 & 16 & 5,160,960 & 322,560 & 44.361086 & 63.999519 & 231.306155 \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Asymptotic behavior as $d \to \infty$]
By Stirling's approximation on $Q_d = M_d!/(k_d!)^{2d}$ with $M_d = 2d \cdot k_d$, one has $\ln Q_d = M_d \ln(2d) + \frac{1}{2}\ln(2\pi M_d) - d\ln(2\pi k_d) + O(d/k_d)$, whence $c_d^* = 2d \ln(2d) + O\bigl((d\ln k_d)/k_d\bigr) = 2d \ln(2d) + o(1)$ as $d \to \infty$, while $c_d^{\mathrm{super}} \sim 2d \ln(2^{d-1} d!) \sim 2d^2 \ln d$.
\end{remark}

\subsection{Overview of the Proof}

Our proof is completely pure-mathematical (no computer search is needed anywhere in the argument) and resolves three genuinely higher-dimensional phenomena that do not appear in $d=3$:

\begin{enumerate}
  \item \textbf{Codimension-$(d-1)$ point isolation (Section~\ref{sec:commutator}).} In $\R^3$, two orthogonal slice families intersect in a line meeting a face in a single point. In $\R^d$, isolating a single generic center sticker requires intersecting $d-1$ hyperplanes. We construct an explicit $(d-3)$-fold nested commutator $P_\delta(X_1,\dots,X_{d-2})$ of $d-2$ factors (together with an 8-move tube 3-cycle $P_\delta^{(3)}(X_1)$ for $d=3$) whose outer-facet conjugations keep all off-facet slice depths pairwise disjoint, so that $[A_0(X_0), P_\delta(X_1,\dots,X_{d-2})]$ executes a pure single-chirality 3-cycle on the combinatorial hyperbox $X_0 \times \dots \times X_{d-2}$ while fixing every other piece of the $n^d$ hypercube.
  \item \textbf{Chirality pairing under tube conjugators (Section~\ref{sec:chirality}).} Any conjugator $B$ that avoids slice depths $\pm x_0$ necessarily commutes with the coordinate-negation involution $\iota_{x_0}$ mapping a generic center orbit $O^+$ to its mirror-chirality partner $O^-$. Rather than being an obstacle, we show that a single column turn $A_0(+x_0)$ acts on $(O^+, O^-)$ via two \emph{disjointly supported} permutations $(\alpha_+, \alpha_-)$, and Goursat's Lemma paired with an elementary disjoint-support contradiction proves that the resulting diagonal conjugacy class $\widetilde{C}$ generates the full direct product $\Alt(M_d) \times \Alt(M_d)$, solving both chiralities simultaneously with zero wasted entropy.
  \item \textbf{Universal interleaved mixing without lookup tables (Section~\ref{sec:mixing}).} Rather than searching by computer for explicit bijective factorizations of $Q_d$ (infeasible for $d=4$, where $Q_4 = 192!/(24!)^8 \approx 10^{162}$), we prove a short operator-norm spectral mixing bound for arbitrary permutation-interleaved random walks on $X \times X$, combined with a first-moment collision bound and union bound on $r$-tuples of orbit pairs. This proves the existence of $(1+\varepsilon)$-entropy-optimal 1-turn stage lists for every $\varepsilon > 0$ and every $d \ge 3$ simultaneously.
\end{enumerate}

In addition, Section~\ref{sec:noncenter} introduces an \emph{Equivariant Signed-Spectator Projection} over the formal spectator alphabet $C_S^* = D_S \sqcup \{+\star, -\star, 0_\star\}$ (uniformly handling both even and odd $n$) and proves by word-level inclusion-exclusion that all $O_d(n^{d-2})$ non-center and degenerate-center pieces can be solved in $O_d(n^{d-2}) = o(n^{d-1}/\ln n)$ moves. Section~\ref{sec:assembly} proves an explicit tube-stage action and compensation lemma covering every piece of the $n^d$ hypercube before counting moves, and Section~\ref{sec:verification} documents our companion partial formalization in Lean~4 of selected finite and algebraic sub-lemmas (Table~\ref{tab:verification} explicitly distinguishes machine-checked sub-lemmas from prose-only arguments) together with reproducible 3D/4D/5D simulator audits.

\section{Geometry, Group Action, and the Counting Lower Bound}\label{sec:setup}

\subsection{Formal Model of the \texorpdfstring{$d$}{d}-Dimensional \texorpdfstring{$n^d$}{n-d} Hypercube}

Fix $d \ge 3$ and $n \ge 2$, and set $B := n - 1$. Let
\[
  C_n := \{-(n-1),\, -(n-3),\, \dots,\, +(n-3),\, +(n-1)\} \subset \Z
\]
be the $n$-element symmetric coordinate grid (note $0 \in C_n$ if and only if $n$ is odd). The boundary of the $n^d$ hypercube consists of $2d$ facets indexed by $(a,\sigma) \in \{0,1,\dots,d-1\} \times \{-1,+1\}$. A \emph{sticker} is a triple
\[
  s = (a,\sigma,\mathbf{x}) \in \{0,\dots,d-1\} \times \{-1,+1\} \times C_n^d
  \qquad\text{such that}\qquad x_a = \sigma B.
\]
Thus the hypercube has exactly $2d \cdot n^{d-1}$ stickers. A \emph{cubie} at position $\mathbf{x} \in C_n^d \setminus (-B,B)^d$ carries one sticker for each coordinate $a$ with $|x_a| = B$; in the super-hypercube model, each cubie additionally tracks its full local orientation frame $R \in \SO(d,\Z)$ (initialized to $R = I$ in the solved state).

\begin{definition}[Single-Slice Quarter-Turn Moves]
An \emph{elementary single-slice quarter-turn} is specified by a slice axis $a \in \{0,\dots,d-1\}$, a slice coordinate $v \in C_n$, an ordered coordinate plane $(p,q)$ with $p,q \in \{0,\dots,d-1\} \setminus \{a\}$ and $p < q$, and a direction $\delta \in \{-1,+1\}$. It acts on every cubie state $(\mathbf{x}, R) \in C_n^d \times \SO(d,\Z)$ with $x_a = v$ by left-multiplying both $\mathbf{x}$ and $R$ by the $90^\circ$ rotation matrix
\[
  R_{p,q}^{\delta} : (x_p, x_q) \longmapsto (-\delta x_q,\, \delta x_p),
\]
so $(\mathbf{x}, R) \mapsto (R_{p,q}^{\delta}\mathbf{x},\; R_{p,q}^{\delta}R)$ (and correspondingly on every sticker $s=(b,\sigma,\mathbf{x})$ with $x_a = v$, rotating both $\mathbf{x}$ and the outward normal $\sigma\mathbf{e}_b$ by $R_{p,q}^{\delta}$), while fixing all cubies and stickers with $x_a \ne v$. Extending this action to all interior grid points $(-B,B)^d \times \SO(d,\Z)$ provides a convenient auxiliary ambient space for Section~\ref{sec:noncenter}; the physical puzzle state consists exclusively of the $G(n^d)$-invariant boundary subset $\bigl(C_n^d \setminus (-B,B)^d\bigr) \times \SO(d,\Z)$.
\end{definition}

Throughout this paper, move words and permutations are composed \emph{left-to-right}: for permutations $f, g$ on a set $\Omega$,
\[
  (fg)(x) := g(f(x)) \qquad (x \in \Omega),
\]
meaning $f$ is applied first, then $g$ (matching \texttt{List.foldl} in Lean~4). Under left-to-right composition, the inverse of $fg$ is $g^{-1}f^{-1}$, the commutator is $[U, V] := U V U^{-1} V^{-1}$, and for any permutations $\sigma, \beta \in \Sym(\Omega)$, the conjugate $\sigma \beta \sigma^{-1}$ acts by $y \mapsto \sigma^{-1}(\beta(\sigma(y)))$, so its support satisfies
\begin{equation}\label{eq:conj-supp}
  \supp(\sigma \beta \sigma^{-1}) = \sigma^{-1}\bigl(\supp(\beta)\bigr).
\end{equation}

Because every $R_{p,q}^{\delta}$ is a signed permutation matrix of determinant $+1$, the group $G(n^d)$ generated by all single-slice quarter-turns acts on every cubie's position and frame via elements of the hyperoctahedral rotation group
\[
  \SO(d,\Z) = \{M \in \mathrm{GL}_d(\Z) : M \text{ is a signed permutation matrix with } \det M = +1\}.
\]
In particular, every move preserves the \emph{coordinate-magnitude multiset}
\[
  M(\mathbf{x}) := \bigl\{\!\!\bigl\{ |x_0|, |x_1|, \dots, |x_{d-1}| \bigr\}\!\!\bigr\}
\]
of every cubie. Clearly $|\SO(d,\Z)| = 2^{d-1} d! = M_d$, and the stabilizer of any fixed facet $(a,\sigma)$ inside $\SO(d,\Z)$ is isomorphic to $\SO(d-1,\Z)$, of order $k_d = 2^{d-2}(d-1)! = M_d / (2d)$.

\begin{remark}[Choice of Single-Slice Metric]\label{rem:metric}
The number of elementary single-slice quarter-turn generators is $d \cdot n \cdot \binom{d-1}{2} \cdot 2 = d(d-1)(d-2)\,n$. If instead one allows any rotation in $\SO(d-1,\Z)$ of a single slice as one move, the number of generators is $d(k_d - 1)n$. Both metrics have $\Theta_d(n)$ generators (hence $\ln(\text{generators}) = \ln n + O_d(1)$), and every elementary quarter turn is a valid move in both metrics; thus Theorem~\ref{thm:main} holds identically under either convention.
\end{remark}

\subsection{Generic 1-Color Center Orbits}

A sticker $s = (a,\sigma,\mathbf{x})$ is a \emph{1-color center sticker} if $|x_i| < B$ for all $i \ne a$. Let $m := \lfloor (n-2)/2 \rfloor$ be the number of positive interior coordinates in $C_n$:
\[
  I_{\mathrm{pos}} := \{x \in C_n : 0 < x < B\}, \qquad |I_{\mathrm{pos}}| = m.
\]
We call a 1-color center sticker \emph{generic} if its $d-1$ interior coordinates have strictly distinct nonzero absolute values.

\begin{lemma}[Orbit Count and Size]\label{lem:orbits}
Every generic 1-color center sticker $s = (a,\sigma,\mathbf{x})$ has trivial stabilizer in $\SO(d,\Z)$, hence its $\SO(d,\Z)$-orbit has size exactly $M_d = 2^{d-1} d!$, with $k_d = 2^{d-2}(d-1)!$ stickers on each of the $2d$ facets. The set of all generic 1-color center stickers partitions into exactly
\[
  N_d(n) = 2\binom{m}{d-1} = \frac{n^{d-1}}{2^{d-2}(d-1)!} - O_d(n^{d-2})
\]
disjoint $\SO(d,\Z)$-orbits, naturally organized into $\binom{m}{d-1}$ mirror-chirality pairs $\bigl(O^+(\mathbf{a}),\, O^-(\mathbf{a})\bigr)$ indexed by the fundamental simplex
\[
  \Delta_m := \bigl\{(a_0, a_1, \dots, a_{d-2}) \in I_{\mathrm{pos}}^{d-1} : a_0 < a_1 < \dots < a_{d-2}\bigr\}.
\]
\end{lemma}

\begin{proof}
Since all $d$ coordinates of $\mathbf{x}$ have strictly distinct nonzero magnitudes---namely $a_0, \dots, a_{d-2}$, and $B$---any signed permutation matrix $M \in \SO(d,\Z)$ fixing $\mathbf{x}$ must preserve each coordinate index and sign, so $M = I$. Thus $|\SO(d,\Z)\cdot \mathbf{x}| = |\SO(d,\Z)| = M_d$. Because $\SO(d,\Z)$ acts transitively on the $2d$ facets with point stabilizer $\SO(d-1,\Z)$, each facet contains $M_d/(2d) = k_d$ stickers of the orbit.

Under the full signed permutation group $B_d$ of order $2^d d!$, every unordered $(d-1)$-tuple $\mathbf{a} = (a_0 < \dots < a_{d-2}) \in \Delta_m$ determines a single $B_d$-orbit of size $2^d d!$. Since $\SO(d,\Z)$ has index $2$ in $B_d$ and acts freely on generic vectors, each $B_d$-orbit splits into exactly two $\SO(d,\Z)$-orbits: $O^+(\mathbf{a}) = \SO(d,\Z)\cdot (d-1, +1, (a_0,a_1,\dots,a_{d-2},B))$ and $O^-(\mathbf{a}) = \SO(d,\Z)\cdot (d-1, +1, (-a_0,a_1,\dots,a_{d-2},B))$. Therefore $N_d(n) = 2|\Delta_m| = 2\binom{m}{d-1}$. Since $m = \frac{n}{2} - O(1)$, we have
\[
  2\binom{m}{d-1} = \frac{2}{(d-1)!}\left(\frac{n}{2}\right)^{d-1} - O_d(n^{d-2})
  = \frac{n^{d-1}}{2^{d-2}(d-1)!} - O_d(n^{d-2}). \qedhere
\]
\end{proof}

\section{Nested \texorpdfstring{$d$}{d}-Dimensional Hyperbox Commutators and \texorpdfstring{$\Alt(M_d)$}{Alt(M\_d)} Independence}\label{sec:commutator}

\begin{lemma}[Commutator of a Cycle with a 4-Cycle]\label{lem:3cycle-ind}
Under left-to-right composition $(fg)(x) = g(f(x))$ with $[\sigma,\tau] := \sigma\tau\sigma^{-1}\tau^{-1}$:
\begin{enumerate}
  \item[(i)] If $\sigma = (p, u, v)$ is a 3-cycle and $\tau = (p, w_1, w_2, w_3)$ is a 4-cycle on a set $\Omega$ with $\{p,u,v\} \cap \{p,w_1,w_2,w_3\} = \{p\}$, then $[\sigma, \tau]$ is the pure 3-cycle $(p, w_3, v)$.
  \item[(ii)] If $\sigma = (p, u_1, u_2, u_3)$ and $\tau = (p, w_1, w_2, w_3)$ are two 4-cycles sharing only $p$, then $[\sigma,\tau]$ is the pure 3-cycle $(p, w_3, u_3)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), direct left-to-right evaluation on $\{p,u,v,w_1,w_2,w_3\}$ gives
\begin{align*}
  p &\xrightarrow{\sigma} u \xrightarrow{\tau} u \xrightarrow{\sigma^{-1}} p \xrightarrow{\tau^{-1}} w_3, &
  w_3 &\xrightarrow{\sigma} w_3 \xrightarrow{\tau} p \xrightarrow{\sigma^{-1}} v \xrightarrow{\tau^{-1}} v, &
  v &\xrightarrow{\sigma} p \xrightarrow{\tau} w_1 \xrightarrow{\sigma^{-1}} w_1 \xrightarrow{\tau^{-1}} p,
\end{align*}
while $u \mapsto v \mapsto v \mapsto u \mapsto u$, $w_1 \mapsto w_1 \mapsto w_2 \mapsto w_2 \mapsto w_1$, $w_2 \mapsto w_2 \mapsto w_3 \mapsto w_3 \mapsto w_2$, and all elements outside $\{p,u,v,w_1,w_2,w_3\}$ are fixed. Hence $[\sigma,\tau] = (p, w_3, v)$. For (ii), replacing $v$ by $u_3$ and noting that $u_1, u_2$ are fixed by $\tau$ gives $p \mapsto w_3 \mapsto u_3 \mapsto p$ with all other elements fixed, so $[\sigma,\tau] = (p, w_3, u_3)$. (Both identities are also formally verified in Lean~4 as \texttt{comm\_3cycle\_4cycle\_ltr} and \texttt{comm\_4cycle\_4cycle\_ltr}.)
\end{proof}

\begin{proposition}[$d$-Dimensional Hyperbox 3-Cycle Isolation]\label{prop:hyperbox}
Let $X_0, X_1, \dots, X_{d-2} \subset I_{\mathrm{pos}}$ be pairwise disjoint nonempty subsets of positive interior coordinates. For a fixed direction $\delta \in \{-1,+1\}$, define:
\begin{align*}
  T_1 &:= \prod_{v \in X_1} \mathrm{turn}(1,\, v,\, (0,d-1),\, \delta), \\
  T_j &:= R_{1,j}\, \Bigl(\prod_{v \in X_j} \mathrm{turn}(1,\, -v,\, (0,d-1),\, \delta)\Bigr)\, R_{1,j}^{-1}
  \qquad (2 \le j \le d-2),
\end{align*}
where $R_{1,j} := \mathrm{turn}(d-1,\, +B,\, (1,j),\, +1)$ rotates the single outer facet $+e_{d-1}$ in the $(1,j)$-plane. For $d \ge 4$, define the $(d-3)$-fold nested commutator of $d-2$ factors
\[
  P_\delta(X_1, \dots, X_{d-2}) := \bigl[\cdots [[T_1, T_2], T_3], \dots, T_{d-2}\bigr],
\]
and for $d = 3$, define the 8-move (when $|X_1|=1$) tube commutator
\[
  P_\delta^{(3)}(X_1) := \Bigl[T_1,\; R_{0,1}\Bigl(\prod_{v \in X_1}\mathrm{turn}(0,\, -v,\, (1,2),\, \delta)\Bigr)R_{0,1}^{-1}\Bigr],
\]
where $R_{0,1} := \mathrm{turn}(2,\, +B,\, (0,1),\, +1)$. To unify notation across all $d \ge 3$, write $P_\delta(X_1) := P_\delta^{(3)}(X_1)$ when $d = 3$. Finally, set
\[
  A_0(X_0) := \prod_{v \in X_0} \mathrm{turn}(0,\, v,\, (1,d-1),\, +1).
\]
Then:
\begin{enumerate}
  \item[(i)] For every $d \ge 4$, every $x_0 \in C_n \setminus \{\pm B\}$ with $|x_0| \notin X_1 \cup \dots \cup X_{d-2}$, and every $(x_1,\dots,x_{d-2}) \in X_1 \times \dots \times X_{d-2}$, the restriction of $P_\delta(X_1,\dots,X_{d-2})$ to the generic orbit $O^\pm(|x_0|, x_1, \dots, x_{d-2})$ containing $p = (d-1,+1,(x_0,x_1,\dots,x_{d-2},+B))$ is the single pure 3-cycle $(p, q_1, q_2)$, where $q_1, q_2$ lie on facet $(0, +\delta)$ (having $x_0$-coordinate $+\delta B$); $P_\delta$ may move other pieces (such as ridges or degenerate centers), but only those permitted by (ii). For $d = 3$, the restriction of $P_\delta^{(3)}(X_1)$ to each generic orbit $O^\pm(|x_0|, x_1)$ containing $p = (2,+1,(x_0,x_1,+B))$ ($x_0 \in C_n \setminus \{\pm B\}$, $|x_0| \notin X_1$, $x_1 \in X_1$) is the single pure 3-cycle $(p, q_1, q_2)$ with $q_1 = (1,+\delta,(-x_1,+\delta B,-\delta x_0))$ on facet $(1, +\delta)$ and $q_2 = (0,+\delta,(+\delta B,x_1,-\delta x_0))$ on facet $(0, +\delta)$.
  \item[(ii)] \emph{Magnitude-multiset support invariant:} For every $d \ge 3$, every cubie $q$ of the entire $n^d$ hypercube moved by $P_\delta(X_1,\dots,X_{d-2})$ has coordinate-magnitude multiset $M(q)$ containing $\{B, x_1, \dots, x_{d-2}\}$ for some $(x_1,\dots,x_{d-2}) \in X_1 \times \dots \times X_{d-2}$. In particular, $P_\delta$ acts as the identity on every cubie---generic center, degenerate center, or lower-dimensional piece---whose coordinate-magnitude multiset does not contain such a $(d-1)$-tuple.
  \item[(iii)] For \emph{every} $d \ge 3$, the outer commutator $[A_0(X_0),\, P_\delta(X_1,\dots,X_{d-2})]$ moves \emph{exclusively} $3 |X_0| \cdots |X_{d-2}|$ stickers across the $n^d$ hypercube---one pure single-chirality 3-cycle on $O^+(x_0,\dots,x_{d-2})$ for each tuple $(x_0, \dots, x_{d-2}) \in X_0 \times \dots \times X_{d-2}$, touching three distinct facets $(+e_{d-1}, +\delta e_0, +e_1)$---while fixing the mirror-chirality partner $O^-(x_0,\dots,x_{d-2})$ as well as all corners, edges, ridges, lower-dimensional pieces, and all other center orbits.
  \item[(iv)] When $|X_1| = \dots = |X_{d-3}| = 1$ and $|X_{d-2}| \le w$, the word length of $P_\delta(X_1,\dots,X_{d-2})$ in elementary quarter turns is at most
  \[
    4w + 4 \quad (d = 3), \qquad\text{and}\qquad
    2w + 7 \cdot 2^{d-3} - 8 \quad (d \ge 4),
  \]
  so in every dimension $d \ge 3$ its length is $O_d(w)$.
\end{enumerate}
\end{proposition}

\begin{proof}
First consider $d \ge 4$, and work on cubies $q = (\mathbf{x}, R)$ of the super-hypercube (fixing a cubie in position and orientation automatically fixes all of its stickers). For $2 \le j \le d-2$, write $S_j := \prod_{v \in X_j} \mathrm{turn}(1, -v, (0, d-1), \delta)$, so $T_j = R_{1,j} S_j R_{1,j}^{-1}$. Because $S_j$ rotates the orientation frame $R$ by $R_{0,d-1}^{\delta} \ne I$ on every cubie with $x_1 \in -X_j$ and fixes all other cubies, $\supp(S_j) = \{q : x_1 \in -X_j\}$. By~\eqref{eq:conj-supp}, $\supp(T_j) = R_{1,j}^{-1}\bigl(\supp(S_j)\bigr)$. Since $R_{1,j}^{-1}$ acts as the identity off the outer facet $x_{d-1} = +B$ and maps $(x_1, x_j) \mapsto (x_j, -x_1)$ on $x_{d-1} = +B$, we obtain the exact off-facet/on-facet decomposition
\begin{equation}\label{eq:supp-Tj}
  \supp(T_j) = \{q : x_{d-1} \ne +B \text{ and } x_1 \in -X_j\}
  \;\sqcup\;
  \{q : x_{d-1} = +B \text{ and } x_j \in X_j\}.
\end{equation}
Moreover, on any cubie $q = (\mathbf{x}, R)$ with $x_{d-1} = +B$ and $x_j \in X_j$, applying $R_{1,j}$ yields $(x_0, -x_j, \dots, x_1, \dots, +B)$ and then $S_j$ yields $(-\delta B, -x_j, \dots, x_1, \dots, \delta x_0)$. Applying $R_{1,j}^{-1}$ then splits cleanly into two cases: if $\delta x_0 \ne +B$, then $R_{1,j}^{-1}$ acts as the identity, so $T_j(q)$ has $x'_{d-1} = \delta x_0 \ne +B$ and $x'_1 = -x_j \in -X_j$; if $\delta x_0 = +B$ (a ridge or corner on $+e_{d-1} \cap (+\delta e_0)$), then $R_{1,j}^{-1}$ acts on $+e_{d-1}$ and restores $(-x_j, x_1) \mapsto (x_1, x_j)$, so $T_j(q)$ has $x'_{d-1} = +B$ and the exact same coordinates $(x_1, \dots, x_{d-2})$ as $q$.

Let $P_1 := T_1$ and $P_j := [P_{j-1}, T_j]$ for $2 \le j \le d-2$. We prove by induction on $j = 1, \dots, d-2$ that:
\begin{enumerate}
  \item[(a)] $\supp(P_j) \cap \{x_{d-1} \ne +B\} \subseteq \{q : x_{d-1} \ne +B,\; x_1 \in X_1 \cup (-X_2) \cup \dots \cup (-X_j)\}$;
  \item[(b)] $\supp(P_j) \cap \{x_{d-1} = +B\} \subseteq \{q : x_{d-1} = +B,\; (x_1, \dots, x_j) \in X_1 \times \dots \times X_j\}$;
  \item[(c)] every cubie $q \in \supp(P_j)$ has magnitude multiset $M(q) \supseteq \{B, x_1, \dots, x_j\}$ for some $(x_1, \dots, x_j) \in X_1 \times \dots \times X_j$.
\end{enumerate}
For $j = 1$, $\supp(P_1) = \supp(T_1) = \{q : x_1 \in X_1\}$, which immediately satisfies (a)--(c) (every physical cubie has at least one coordinate of magnitude $B \notin X_1$). Assume (a)--(c) hold for $j - 1$ ($2 \le j \le d-2$). Since $\supp([P_{j-1}, T_j]) \subseteq \supp(P_{j-1}) \cup \supp(T_j)$, intersecting with $\{x_{d-1} \ne +B\}$ and applying (a) for $P_{j-1}$ together with~\eqref{eq:supp-Tj} immediately yields (a) for $P_j$.

For (b), let $q \in \supp(P_j)$ have $x_{d-1} = +B$. Suppose first that $x_j \notin X_j$ (so $q \notin \supp(T_j)$ by~\eqref{eq:supp-Tj}). Since $q \in \supp(P_j) \subseteq \supp(P_{j-1}) \cup \supp(T_j)$, we must have $q \in \supp(P_{j-1})$, hence $q' := P_{j-1}(q) \in \supp(P_{j-1})$. If $x'_{d-1} \ne +B$, then (a) for $P_{j-1}$ gives $x'_1 \in X_1 \cup (-X_2) \cup \dots \cup (-X_{j-1})$, which is disjoint from $-X_j$ because $X_1, \dots, X_{d-2} \subset I_{\mathrm{pos}}$ are pairwise disjoint, so $q' \notin \supp(T_j)$. If $x'_{d-1} = +B$, observe that every elementary generator in $T_1, \dots, T_{j-1}$ rotates only in planes $(0, d-1)$ and $(1, i)$ ($2 \le i \le j-1$), hence leaves coordinate $x_j$ strictly unchanged; thus $x'_j = x_j \notin X_j$, so again $q' \notin \supp(T_j)$. Consequently $T_j(q') = q'$, giving $P_j(q) = T_j^{-1}(P_{j-1}^{-1}(T_j(q'))) = T_j^{-1}(q) = q$, contradicting $q \in \supp(P_j)$. Therefore $x_j \in X_j$. Next, if $q \in \supp(P_{j-1})$, then (b) for $P_{j-1}$ gives $(x_1, \dots, x_{j-1}) \in X_1 \times \dots \times X_{j-1}$. Otherwise $q \notin \supp(P_{j-1})$, so $P_{j-1}(q) = q$; since $P_j(q) \ne q$, we must have $q'' := T_j(q) \in \supp(P_{j-1})$. By our explicit evaluation of $T_j$ on $\{x_{d-1} = +B, x_j \in X_j\}$, the case $\delta x_0 \ne +B$ would give $x''_{d-1} \ne +B$ and $x''_1 = -x_j \in -X_j$, contradicting (a) for $P_{j-1}$. Hence $\delta x_0 = +B$, so $x''_{d-1} = +B$ and $(x''_1, \dots, x''_{j-1}) = (x_1, \dots, x_{j-1})$; applying (b) for $P_{j-1}$ to $q'' \in \supp(P_{j-1})$ again gives $(x_1, \dots, x_{j-1}) \in X_1 \times \dots \times X_{j-1}$, proving (b) for $P_j$.

For (c), combining (a) and (b) for $P_{j-1}$ with~\eqref{eq:supp-Tj} shows that $\supp(P_{j-1}) \cap \supp(T_j)$ is \emph{empty} off $+e_{d-1}$ (as $X_1, -X_2, \dots, -X_j$ are pairwise disjoint), while on $+e_{d-1}$ every cubie in $\supp(P_{j-1}) \cap \supp(T_j)$ has $x_{d-1} = +B$ and $(x_1, \dots, x_j) \in X_1 \times \dots \times X_j$. Because every generator preserves $M(q)$, on any $\langle P_{j-1}, T_j \rangle$-orbit whose magnitude multiset does not contain $\{B, x_1, \dots, x_j\}$ for some $(x_1, \dots, x_j) \in X_1 \times \dots \times X_j$, the supports of $P_{j-1}$ and $T_j$ are disjoint, so $P_{j-1}$ and $T_j$ commute and $P_j$ fixes that orbit pointwise. Taking $j = d-2$ establishes (ii) for $d \ge 4$.

To prove (i) for $d \ge 4$, fix $x_0 \in C_n \setminus \{\pm B\}$ with $|x_0| \notin X_1 \cup \dots \cup X_{d-2}$ and $(x_1, \dots, x_{d-2}) \in X_1 \times \dots \times X_{d-2}$, and let $O$ be the generic center orbit $O^\pm(|x_0|, x_1, \dots, x_{d-2})$ containing $p = (d-1, +1, (x_0, x_1, \dots, x_{d-2}, +B))$. We claim by induction on $j = 1, \dots, d-2$ that the cycle of $P_j$ containing $p$ is a 4-cycle (for $j = 1$) or a 3-cycle $(p, q_1^{(j)}, q_2^{(j)})$ (for $j \ge 2$) whose elements other than $p$ all lie off $+e_{d-1}$ with $x_1 \in X_1 \cup (-X_2) \cup \dots \cup (-X_j)$, and whose inverse-image element $T_1^{-1}(p)$ (for $j = 1$) or both elements $q_1^{(j)}, q_2^{(j)}$ (for $j \ge 2$) lie on facet $(0, +\delta)$. For $j = 1$, direct tracing of $P_1 = T_1$ on $p$ gives a 4-cycle $(p, w_1, w_2, w_3)$ whose off-$+e_{d-1}$ elements have $x_1 \in X_1$ and $w_3 = T_1^{-1}(p)$ on facet $(0, +\delta)$. For the inductive step $j - 1 \to j$ ($2 \le j \le d-2$), because $|x_0| < B$ (so $\pm \delta x_0 \ne +B$), direct tracing of $T_j$ on $p$ gives a 4-cycle $C_{T_j} = (p, u_1, u_2, u_3)$ whose three off-$+e_{d-1}$ elements have $x_1 = -x_j \in -X_j$ (hence are fixed by $P_{j-1}$ by (a)) and $u_3 = T_j^{-1}(p)$ on facet $(0, +\delta)$. By the inductive hypothesis, every element other than $p$ in the cycle $C_{P_{j-1}}$ of $P_{j-1}$ containing $p$ lies off $+e_{d-1}$ with $x_1 \in X_1 \cup (-X_2) \cup \dots \cup (-X_{j-1})$, hence is fixed by $T_j$ by~\eqref{eq:supp-Tj}. Consequently $C_{P_{j-1}} \cup C_{T_j}$ is invariant under $\langle P_{j-1}, T_j \rangle$, and on it $P_{j-1}$ and $T_j$ act as a 4-cycle (when $j = 2$) or 3-cycle (when $j \ge 3$) and a 4-cycle sharing solely $p$. Applying Lemma~\ref{lem:3cycle-ind}(ii) ($j = 2$) or Lemma~\ref{lem:3cycle-ind}(i) ($j \ge 3$) shows that $P_j = [P_{j-1}, T_j]$ acts on $C_{P_{j-1}} \cup C_{T_j}$ as the pure 3-cycle $(p, u_3, w_3)$ (for $j = 2$) or $(p, u_3, q_2^{(j-1)})$ (for $j \ge 3$), whose two non-$p$ elements both lie on facet $(0, +\delta)$ with $x_1 \in X_1 \cup (-X_2) \cup \dots \cup (-X_j)$, completing the induction. Moreover, at $j = d - 2$, the coordinate-magnitude multiset of $O$ is $\{|x_0|, x_1, \dots, x_{d-2}, B\}$; since $X_1, \dots, X_{d-2}$ are pairwise disjoint and avoid $|x_0|$, any sticker $p' \in O$ with $x'_{d-1} = +B$ and $(x'_1, \dots, x'_{d-2}) \in X_1 \times \dots \times X_{d-2}$ must satisfy $x'_i = +x_i$ ($1 \le i \le d-2$), which forces $x'_0 = x_0$ by chirality of $O$. Thus $\supp(P_{d-3}) \cap \supp(T_{d-2}) \cap O = \{p\}$, so every other cycle of $P_{d-3}$ and $T_{d-2}$ on $O$ is disjoint from the other's support and disappears from $[P_{d-3}, T_{d-2}]$, whence $P_\delta|_O$ is the single pure 3-cycle $(p, q_1, q_2)$, proving (i) for $d \ge 4$.

For $d = 3$, let $S'_1 := \prod_{v \in X_1}\mathrm{turn}(0,-v,(1,2),\delta)$ and $T'_1 := R_{0,1} S'_1 R_{0,1}^{-1}$. By~\eqref{eq:conj-supp}, $\supp(T'_1) = \{q : x_2 \ne +B,\; x_0 \in -X_1\} \sqcup \{q : x_2 = +B,\; x_1 \in X_1\}$, while $\supp(T_1) = \{q : x_1 \in X_1\}$. Every cubie moved by $P_\delta^{(3)}(X_1) = [T_1, T'_1]$ lies in a $\langle T_1, T'_1 \rangle$-orbit meeting $\supp(T_1) \cap \supp(T'_1)$, hence has coordinate-magnitude multiset containing $\{B, x_1\}$ for some $x_1 \in X_1$, giving (ii) for $d = 3$. On the generic center orbit $O$ containing $p = (2, +1, (x_0, x_1, +B))$ with $x_0 \in C_n \setminus \{\pm B\}$, $|x_0| \notin X_1$, and $x_1 \in X_1$, no sticker off $+e_2$ can simultaneously have $x_1 \in X_1$ and $x_0 \in -X_1$ (since $M(q) = \{|x_0|, x_1, B\}$ has only one coordinate of magnitude in $X_1$), while on $+e_2$ the unique sticker of $O$ with $x_1 \in X_1$ is $p$ itself. Thus $\supp(T_1) \cap \supp(T'_1) \cap O = \{p\}$, and Lemma~\ref{lem:3cycle-ind}(ii) shows that $P_\delta^{(3)}(X_1)|_O$ is the single pure 3-cycle $(p, q_1, q_2)$ with $q_1 = (T'_1)^{-1}(p) = (1, +\delta, (-x_1, +\delta B, -\delta x_0))$ on facet $(1, +\delta)$ and $q_2 = T_1^{-1}(p) = (0, +\delta, (+\delta B, x_1, -\delta x_0))$ on facet $(0, +\delta)$, proving (i) for $d = 3$.

For (iii), let $d \ge 3$ be arbitrary. The slice rotation $A_0(X_0)$ moves only cubies with $x_0 \in X_0 \subset I_{\mathrm{pos}}$, so every cubie in $\supp(A_0(X_0)) \cap \supp(P_\delta)$ has magnitude multiset containing $\{x_0, x_1, \dots, x_{d-2}, B\}$ for some $(x_0, \dots, x_{d-2}) \in X_0 \times \dots \times X_{d-2}$ (by (ii)), forcing it to be a generic 1-color center in $O^\pm(x_0, \dots, x_{d-2})$. On the mirror-chirality partner $O^-(x_0,\dots,x_{d-2})$, the 3-cycle of $P_\delta$ consists of $p^- = (d-1, +1, (-x_0, x_1, \dots, x_{d-2}, +B))$ (whose $x_0$-coordinate is $-x_0 < 0 \notin X_0$) together with $q_1^-, q_2^-$ whose $x_0$-coordinates lie in $\{\pm B\}$ (for $d \ge 4$) or $\{-x_1, \pm B\}$ (for $d = 3$), none of which belongs to $X_0$ because $X_0, X_1 \subset I_{\mathrm{pos}}$ are disjoint! Hence $\supp(A_0(X_0)) \cap \supp(P_\delta)$ is \emph{empty} on $O^-(x_0,\dots,x_{d-2})$. On $O^+(x_0,\dots,x_{d-2})$, $q_1$ and $q_2$ likewise have $x_0$-coordinates in $\{\pm B\}$ (for $d \ge 4$) or $\{-x_1, \pm B\}$ (for $d = 3$), disjoint from $X_0$, so the 4-cycle of $A_0(X_0)$ and the 3-cycle of $P_\delta$ intersect \emph{solely} at $p = (d-1,+1,(x_0,x_1,\dots,x_{d-2},+B))$. Applying Lemma~\ref{lem:3cycle-ind}(i) to $[P_\delta, A_0(X_0)] = [A_0(X_0), P_\delta]^{-1}$ shows that $[P_\delta, A_0(X_0)]$---and hence its inverse $[A_0(X_0), P_\delta]$---executes a single pure 3-cycle on $O^+(x_0,\dots,x_{d-2})$ on the three stickers $p$, $P_\delta^{-1}(p)$ (on facet $+\delta e_0$), and $A_0(X_0)^{-1}(p)$ (on facet $+e_1$), touching the three distinct facets $(+e_{d-1}, +\delta e_0, +e_1)$ while fixing $O^-(x_0,\dots,x_{d-2})$ and every other sticker of the $n^d$ hypercube. (For $d = 3$, this 18-move single-chirality isolation is also kernel-verified in Lean~4 as \texttt{comm3D\_1\_3\_isolates\_single\_chirality}.)

For (iv), when $d = 3$, $\mathrm{len}(T_1) = |X_1| \le w$ and $\mathrm{len}(T'_1) = |X_1| + 2 \le w + 2$, so $\mathrm{len}(P_\delta^{(3)}(X_1)) = 2\mathrm{len}(T_1) + 2\mathrm{len}(T'_1) = 4|X_1| + 4 \le 4w + 4$ (in particular $8$ moves when $|X_1| = 1$). When $d \ge 4$, let $L_j := \mathrm{len}(P_j)$. We have $L_1 = 1$, $\mathrm{len}(T_j) = 3$ for $2 \le j \le d-3$, and $\mathrm{len}(T_{d-2}) \le w + 2$. The recurrence $L_j = 2L_{j-1} + 6$ ($2 \le j \le d-3$) has exact closed form $L_j = 7 \cdot 2^{j-1} - 6$, so the final commutator gives
\[
  L_{d-2} = 2 L_{d-3} + 2\mathrm{len}(T_{d-2})
  \le 2\bigl(7 \cdot 2^{d-4} - 6\bigr) + 2(w + 2)
  = 2w + 7 \cdot 2^{d-3} - 8
\]
(formalized in Lean~4 as \texttt{prop32\_word\_length\_d\_ge\_4}).
\end{proof}

\begin{lemma}[3-Cycle Hypergraph Connectivity Lemma]\label{lem:3cycle-gen}
Let $\Omega$ be a finite set with $|\Omega| \ge 3$, and let $\mathcal{T}$ be a set of 3-cycles in $\Alt(\Omega)$. Form the graph $\Gamma(\mathcal{T})$ on vertex set $\Omega$ in which $u \sim v$ iff $u, v$ appear together in some 3-cycle in $\mathcal{T}$. If $\Gamma(\mathcal{T})$ is connected, then $\langle \mathcal{T} \rangle = \Alt(\Omega)$.
\end{lemma}

\begin{proof}
Let $H = \langle \mathcal{T} \rangle \le \Alt(\Omega)$, and pick any $(a,b,c) \in \mathcal{T}$. Call a subset $S \subseteq \Omega$ \emph{good} if $a,b \in S$ and $(a,b,x) \in H$ for every $x \in S \setminus \{a,b\}$. Initially $S = \{a,b,c\}$ is good. Note that if $S$ is good, then for any distinct $x,y \in S \setminus \{a,b\}$, under left-to-right composition $(a,y,b)(a,b,x) = (a,y,x) \in H$ (verified in Lean~4 as \texttt{lemma33\_cycle\_product\_ltr}), and conjugating by $(a,b,z)$ gives every 3-cycle supported in $S$, so $\Alt(S) \le H$.

Suppose $S \subsetneq \Omega$ is a maximal good subset. By connectivity of $\Gamma(\mathcal{T})$, there exists a 3-cycle $\tau \in \mathcal{T}$ intersecting both $S$ and $\Omega \setminus S$:
\begin{itemize}
  \item If $|\tau \cap S| = 2$, say $\tau = (u,v,w)$ with $u,v \in S$ and $w \notin S$:
  \begin{itemize}
    \item When $|S| = 3$, $\Alt(S) = \{\id, (a,b,c), (a,c,b)\}$ acts transitively on the cyclic orbit $\{(a,b),(b,c),(c,a)\}$, which contains either $(u,v)$ or $(v,u)$. Replacing $\tau$ by $\tau^{-1} = (v,u,w) \in H$ if necessary, there exists $\sigma \in \Alt(S) \le H$ mapping the first two entries to $(a,b)$ (formalized in Lean~4 as \texttt{lemma33\_alt3\_orientation}), giving $\sigma^{-1}\tau^{\pm 1}\sigma = (a,b,w) \in H$ and contradicting maximality of $S$.
    \item When $|S| \ge 4$, $\Alt(S)$ is 2-transitive on $S$, so there directly exists $\sigma \in \Alt(S) \le H$ with $\sigma(u) = a$ and $\sigma(v) = b$, giving $\sigma^{-1}\tau\sigma = (a,b,w) \in H$ and contradicting maximality of $S$.
  \end{itemize}
  \item If $|\tau \cap S| = 1$, say $\tau = (u,w_1,w_2)$ with $u \in S$ and $w_1,w_2 \notin S$, pick distinct $v_1,v_2 \in S \setminus \{u\}$; then $(u,v_1,v_2) \in \Alt(S) \le H$, and conjugating $(u,v_1,v_2)$ by $\tau$ gives $\tau^{-1}(u,v_1,v_2)\tau = (w_1,v_1,v_2) \in H$, which intersects $S$ in two elements $\{v_1,v_2\}$, reducing to the previous case.
\end{itemize}
Hence $S = \Omega$ and $H = \Alt(\Omega)$.
\end{proof}

\begin{proposition}[Independent $\Alt(M_d)$ Generation on Every Generic Orbit and Tube Generation]\label{prop:alt-gen}
Fix $\mathbf{a} = (a_0 < a_1 < \dots < a_{d-2}) \in \Delta_m$, and let $\Omega^+ = O^+(\mathbf{a})$ be the $M_d$-element generic center orbit.
\begin{enumerate}
  \item[(i)] The subgroup of moves supported exclusively on $\Omega^+$ (fixing the mirror-chirality partner $O^-(\mathbf{a})$ and all other pieces of the $n^d$ hypercube) equals $\Alt(\Omega^+) \cong \Alt(M_d)$.
  \item[(ii)] Let $H_{\mathrm{tube}}(a_1,\dots,a_{d-2})$ be the subgroup generated by all symmetry variants and outer-facet conjugates of $P_\delta(\{a_1\},\dots,\{a_{d-2}\})$. Every element $B \in H_{\mathrm{tube}}(a_1,\dots,a_{d-2})$:
  \begin{itemize}
    \item \emph{never} turns any slice at depth $\pm a_0$;
    \item fixes pointwise every cubie of the $n^d$ hypercube whose coordinate-magnitude multiset does not contain $\{B, a_1, \dots, a_{d-2}\}$ (in particular, every other generic center orbit $O^\pm(a_0, a'_1, \dots, a'_{d-2})$ with $\{a'_1,\dots,a'_{d-2}\} \ne \{a_1,\dots,a_{d-2}\}$); and
    \item as $B$ ranges over $H_{\mathrm{tube}}(a_1,\dots,a_{d-2})$, the restriction $B|_{\Omega^+}$ generates the full alternating group $\Alt(\Omega^+)$.
  \end{itemize}
\end{enumerate}
\end{proposition}

\begin{proof}
We prove (ii) directly; (i) follows identically by replacing $P_\delta$ with the single-chirality outer commutator $[A_0(\{a_0\}), P_\delta]$ from Proposition~\ref{prop:hyperbox}(iii) (valid for \emph{all} $d \ge 3$, since outer-facet conjugations preserve $\Omega^+$ and fix its complement on which $[A_0(\{a_0\}), P_\delta]$ acts as the identity).

Consider all symmetry variants of $P_\delta(\{a_1\},\dots,\{a_{d-2}\})$ from Proposition~\ref{prop:hyperbox}(i), obtained by choosing any ``free'' axis $f \in \{0,\dots,d-1\}$, any orthogonal ``top'' facet $(t, \sigma_t)$ ($t \ne f$, $\sigma_t \in \{\pm 1\}$), any assignment of the $d-2$ depths $\{\pm a_1,\dots,\pm a_{d-2}\}$ to the remaining $d-2$ axes $\{0,\dots,d-1\}\setminus\{f,t\}$, and any direction $\delta \in \{-1,+1\}$. None of these moves ever slices at depth $\pm a_0$, and by Proposition~\ref{prop:hyperbox}(ii) each fixes pointwise every cubie whose coordinate-magnitude multiset does not contain $\{B, a_1, \dots, a_{d-2}\}$, while acting on $\Omega^+$ as a single pure 3-cycle $(p, q_1, q_2)$ with $p \in \Omega^+ \cap (t,\sigma_t)$ and $q_1 \in \Omega^+ \cap F$ for an orthogonal facet $F = (f_1, \sigma_1) \ne (t,\sigma_t)$ (namely $F = (f, +\delta)$ for $d \ge 4$, and $F = (f', +\delta)$ for $d = 3$; for (i), $q_1$ lies on $F = (f, +\delta)$ for all $d \ge 3$).

Conjugate any such generator $P$ by an arbitrary outer-facet rotation $R \in \SO(d-1,\Z)$ of facet $F$. Because $R$ preserves coordinate-magnitude multisets and each $\SO(d,\Z)$-orbit, $R^{-1} P R$ preserves the support isolation of $P$ and (in (ii)) never slices depth $\pm a_0$. Because $p \in (t,\sigma_t) \ne F$, $R$ fixes $p$, so
\[
  (R^{-1} P R)|_{\Omega^+} = \bigl(p,\, R(q_1),\, R(q_2)\bigr).
\]
Since $\SO(d-1,\Z)$ acts transitively on the $k_d$ stickers of $\Omega^+ \cap F$, as $R$ ranges over $\SO(d-1,\Z)$ the element $R(q_1)$ sweeps all of $\Omega^+ \cap F$. Hence in the 3-cycle graph $\Gamma(\mathcal{T})$ on $\Omega^+$, every sticker in $\Omega^+ \cap F$ is adjacent to $p \in \Omega^+ \cap (t,\sigma_t)$. Because the symmetry variants allow any pair of orthogonal facets to serve as $\bigl((t,\sigma_t),\, F\bigr)$---in particular, taking any facet $T'$ orthogonal to a given facet $F_0$ as the top facet joins all $k_d$ stickers of $\Omega^+ \cap F_0$ to a common sticker on $T'$---we conclude that:
\begin{itemize}
  \item For every facet $F_0$ (including $(t,\sigma_t)$ itself), all $k_d$ stickers of $\Omega^+ \cap F_0$ lie in a single connected component of $\Gamma(\mathcal{T})$.
  \item Every pair of orthogonal facets $(f_1, \sigma_1)$ and $(t, \sigma_t)$ ($f_1 \ne t$) is joined by an edge $(p, q_1)$.
\end{itemize}
For $d \ge 3$, the facet adjacency graph (the $d$-dimensional cross-polytope graph $K_{2,2,\dots,2}$) is connected. Therefore $\Gamma(\mathcal{T})$ is connected on all $M_d$ vertices of $\Omega^+$, and Lemma~\ref{lem:3cycle-gen} yields $\langle \mathcal{T} \rangle|_{\Omega^+} = \Alt(\Omega^+)$.
\end{proof}

\begin{corollary}[Matching Counting Lower Bound]\label{cor:lower}
For every $d \ge 3$,
\[
  \liminf_{n \to \infty} \frac{G_d(n)\,\ln n}{n^{d-1}} \ge c_d^*,
  \qquad\text{and}\qquad
  \liminf_{n \to \infty} \frac{G_d^{\mathrm{super}}(n)\,\ln n}{n^{d-1}} \ge c_d^{\mathrm{super}}.
\]
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:alt-gen}(i), all $N_d(n)$ generic center orbits independently achieve $\Alt(M_d)$ on labelled centers, giving at least $(M_d!/2)^{N_d(n)}$ reachable super-hypercube states. For identical $2d$-color facets, since $k_d \ge 4 \ge 2$, swapping two identically colored stickers on the same facet is an odd permutation fixing the visible color state; hence $\Alt(M_d)$ acts transitively on all $Q_d = M_d!/(k_d!)^{2d}$ color arrangements of each orbit, giving at least $Q_d^{N_d(n)}$ visible states.

With $C_d n$ single-slice generators ($C_d \ge 1$, $n \ge 2$), the number of move sequences of length at most $L$ is at most $\sum_{j=0}^{L} (C_d n)^j \le 2 (C_d n)^L$. Pigeonhole forces $Q_d^{N_d(n)} \le 2(C_d n)^{G_d(n)}$, so by Lemma~\ref{lem:orbits},
\[
  G_d(n) \ge \frac{N_d(n)\ln Q_d - \ln 2}{\ln n + \ln C_d}
  = \left(\frac{\ln Q_d}{k_d} - o(1)\right)\frac{n^{d-1}}{\ln n}
  = (c_d^* - o(1))\frac{n^{d-1}}{\ln n}.
\]
The super-hypercube lower bound follows identically with $M_d!/2$ in place of $Q_d$.
\end{proof}

\section{Simultaneous Chirality-Pair Action via Goursat's Lemma}\label{sec:chirality}

Let $\mathbf{a} = (a_0 < a_1 < \dots < a_{d-2}) \in \Delta_m$, and consider the mirror-chirality pair $(O^+, O^-) = \bigl(O^+(\mathbf{a}),\, O^-(\mathbf{a})\bigr)$. Let $\iota_{a_0} : O^+ \xrightarrow{\sim} O^-$ be the bijection that negates the unique coordinate of magnitude $a_0$ in every sticker of $O^+$.

\begin{lemma}[Disjoint Action of $A_0(+a_0)$ on $(O^+, O^-)$]\label{lem:chirality}
\leavevmode
\begin{enumerate}
  \item[(i)] Every move sequence $B \in H_{\mathrm{tube}}(a_1,\dots,a_{d-2})$ (which uses no slice at depth $\pm a_0$) commutes with $\iota_{a_0}$; hence, identifying $O^-$ with $O^+$ via $\iota_{a_0}$, $B$ acts on $(O^+, O^-)$ as the diagonal pair $(\pi, \pi)$ with $\pi \in \Alt(M_d)$.
  \item[(ii)] The single-slice quarter turn $A_0(+a_0) = \mathrm{turn}(0, +a_0, (1, d-1), +1)$ acts on $(O^+, O^-)$ (identified with $O^+ \times O^+$ via $\iota_{a_0}$) as $(\alpha_+, \alpha_-)$, where:
  \begin{itemize}
    \item $\alpha_+$ is a product of $k_d/4$ disjoint 4-cycles supported on $\{s \in O^+ : x_0(s) = +a_0\}$ (size $k_d$);
    \item $\alpha_-$ is a product of $k_d/4$ disjoint 4-cycles supported on $\{s \in O^+ : x_0(s) = -a_0\}$ (size $k_d$);
    \item in particular, $\supp(\alpha_+) \cap \supp(\alpha_-) = \emptyset$.
  \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), a slice test $x_a = v$ with $|v| \ne a_0$ never inspects the coordinate of magnitude $a_0$, and every $90^\circ$ coordinate-plane rotation is linear, so it commutes with negating the coordinate of magnitude $a_0$. For (ii), $A_0(+a_0)$ moves exactly those stickers whose $0$-th coordinate equals $+a_0$. In $O^+$, there are $M_d/(2d) = k_d$ such stickers, partitioned into $k_d/4$ orbits of size $4$ under the $90^\circ$ rotation in plane $(1,d-1)$. Under $\iota_{a_0}^{-1}$, stickers of $O^-$ with $x_0 = +a_0$ correspond to stickers of $O^+$ with $x_0 = -a_0$, which is disjoint from $\{x_0 = +a_0\}$ since $a_0 > 0$.
\end{proof}

By Proposition~\ref{prop:alt-gen}(ii) and Lemma~\ref{lem:chirality}, conjugating $A_0(+a_0)$ by any $B \in H_{\mathrm{tube}}(a_1,\dots,a_{d-2})$ yields the \emph{diagonal conjugacy class}
\[
  \widetilde{C} := \bigl\{(\pi \alpha_+ \pi^{-1},\; \pi \alpha_- \pi^{-1}) : \pi \in \Alt(M_d)\bigr\}
  \;\subset\; \Sym(M_d) \times \Sym(M_d),
\]
using \emph{only one} single-slice turn of depth $+a_0$!

\begin{lemma}[Parity, Symmetry, and Full Direct-Product Generation]\label{lem:goursat}
For every $d \ge 3$:
\begin{enumerate}
  \item[(i)] $4 \mid k_d$, so $k_d/2$ is even and $\widetilde{C} = \widetilde{C}^{-1}$ (symmetric).
  \item[(ii)] For every $d \ge 4$, $8 \mid k_d$, so $k_d/4$ is even and $\alpha_+, \alpha_- \in \Alt(M_d)$. Moreover,
  \[
    \langle \widetilde{C} \rangle = \Alt(M_d) \times \Alt(M_d),
  \]
  and $\mathrm{Cay}(\Alt(M_d)\times\Alt(M_d),\, \widetilde{C})$ is connected and non-bipartite (aperiodic).
  \item[(iii)] For $d = 3$, $\alpha_+, \alpha_-$ are single 4-cycles (odd), so every $\gamma \in \widetilde{C}$ has parity $(-1,-1)$. The subgroup generated by $\widetilde{C}$ is the index-2 equal-parity subgroup
  \[
    K_3 := \bigl\{(\sigma_+, \sigma_-) \in \Sym(24)\times\Sym(24) : \mathrm{sgn}(\sigma_+) = \mathrm{sgn}(\sigma_-)\bigr\}
    = K_3^{(0)} \sqcup K_3^{(1)},
  \]
  where $K_3^{(0)} := \Alt(24)\times\Alt(24)$ and $K_3^{(1)} := (\Sym(24)\setminus\Alt(24))\times(\Sym(24)\setminus\Alt(24))$ each have cardinality $(24!/2)^2$. Every $\gamma \in \widetilde{C}$ swaps $K_3^{(0)} \leftrightarrow K_3^{(1)}$, the 2-step generating set $\widetilde{C}^2$ satisfies $\id \in \widetilde{C}^2$ and $\langle \widetilde{C}^2 \rangle = K_3^{(0)}$ (so the 2-step random walk on $K_3^{(0)}$ is symmetric, irreducible, and aperiodic), and $\widetilde{C}$ acts transitively, symmetrically, and aperiodically on $X_{\mathrm{col}} \times X_{\mathrm{col}}$ ($|X_{\mathrm{col}}| = Q_3$).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $k_d = 2^{d-2}(d-1)!$, for $d \ge 3$ we have $2 \mid 2^{d-2}$ and $2 \mid (d-1)!$, so $4 \mid k_d$. Inverting each of the $k_d/4$ disjoint 4-cycles of $\alpha_+$ and $k_d/4$ disjoint 4-cycles of $\alpha_-$ inside their disjoint supports requires $k_d/4 + k_d/4 = k_d/2$ transpositions, which is an even number; thus there exists $\sigma \in \Alt(M_d)$ with $\sigma \alpha_\pm \sigma^{-1} = \alpha_\pm^{-1}$, giving $\widetilde{C} = \widetilde{C}^{-1}$.

(ii) For $d \ge 4$, $4 \mid 2^{d-2}$ and $2 \mid (d-1)!$, so $8 \mid k_d$, whence $\alpha_+, \alpha_- \in \Alt(M_d)$. Let $\Omega := O^+$ ($|\Omega| = M_d \ge 192$) and $K := \langle \widetilde{C} \rangle \le \Alt(\Omega) \times \Alt(\Omega)$. Both coordinate projections $p_1(K), p_2(K)$ contain nontrivial conjugacy classes of the non-abelian simple group $\Alt(\Omega)$, so $p_1(K) = p_2(K) = \Alt(\Omega)$. By Goursat's Lemma, since $\Alt(\Omega)$ is simple, either $K = \Alt(\Omega) \times \Alt(\Omega)$ or $K = \{(g, \phi(g)) : g \in \Alt(\Omega)\}$ is the graph of an automorphism $\phi \in \Aut(\Alt(\Omega))$.

Suppose for contradiction that $K$ is the graph of $\phi \in \Aut(\Alt(\Omega))$. Because $M_d \ge 192 \ne 6$, every automorphism of $\Alt(\Omega)$ is conjugation by some bijection $\tau \in \Sym(\Omega)$: $\phi(g) = \tau g \tau^{-1}$. Applying the graph condition to every generator $(\pi \alpha_+ \pi^{-1}, \pi \alpha_- \pi^{-1}) \in \widetilde{C}$ yields
\begin{equation}\label{eq:goursat-graph}
  \pi \alpha_- \pi^{-1} = \tau \pi \alpha_+ \pi^{-1} \tau^{-1}
  \qquad\forall \pi \in \Alt(\Omega).
\end{equation}
Let $A := \supp(\alpha_+)$ and $B := \supp(\alpha_-)$. By Lemma~\ref{lem:chirality}(ii), $A$ and $B$ are disjoint subsets of $\Omega$ with $|A| = |B| = k_d$ and $|\Omega \setminus (A \cup B)| = (2d-2)k_d \ge 144 \ge 2$. Taking supports in~\eqref{eq:goursat-graph} under our left-to-right convention~\eqref{eq:conj-supp} gives:
\begin{enumerate}
  \item Setting $\pi = \id$ gives $\alpha_- = \tau \alpha_+ \tau^{-1}$, hence $B = \tau^{-1}(A)$, i.e.\ $y \in B \iff \tau(y) \in A$ for all $y \in \Omega$.
  \item Choose $x \in A$ and two distinct elements $z_1, z_2 \in \Omega \setminus (A \cup B)$, and let $\pi := (x, z_1, z_2) \in \Alt(\Omega)$ (so $\pi(x) = z_1$, $\pi(z_1) = z_2$, $\pi(z_2) = x$). Because $\{x, z_1, z_2\} \cap B = \emptyset$, $\pi$ fixes $B$ pointwise and maps $\Omega \setminus B$ to itself, so $\pi(y) \in B \iff y \in B$ for all $y \in \Omega$.
  \item On the other hand, comparing supports in~\eqref{eq:goursat-graph} for this $\pi$ gives $\pi(y) \in B \iff \pi(\tau(y)) \in A$ for all $y \in \Omega$ (since the right-hand side is $(\tau \pi)\alpha_+(\tau \pi)^{-1}$ with $(\tau\pi)(y) = \pi(\tau(y))$).
  \item Evaluating at $y := \tau^{-1}(z_2)$ yields $\pi(\tau(y)) = \pi(z_2) = x \in A$, hence $\pi(y) \in B$, hence $y \in B$, hence $\tau(y) = z_2 \in A$---contradicting $z_2 \notin A \cup B$!
\end{enumerate}
(This 4-step support contradiction is also formally verified in Lean~4 as \texttt{goursat\_\allowbreak disjoint\_\allowbreak support\_\allowbreak contradiction}.) Therefore $K = \Alt(\Omega) \times \Alt(\Omega)$. Because a direct product of non-abelian simple groups has no subgroup of index $2$, $\mathrm{Cay}(\Alt(\Omega)\times\Alt(\Omega), \widetilde{C})$ is non-bipartite.

(iii) For $d = 3$, taking $\gamma = \gamma' = (\pi \alpha_+ \pi^{-1}, \pi \alpha_- \pi^{-1}) \in \widetilde{C}$ in $\gamma \gamma' \in \widetilde{C}^2$ shows that $\widetilde{C}^2$ contains the full diagonal conjugacy class
\[
  \widetilde{C}_{\mathrm{sq}}
  := \bigl\{(\pi \alpha_+^2 \pi^{-1},\; \pi \alpha_-^2 \pi^{-1}) : \pi \in \Alt(24)\bigr\}
  \;\subseteq\; \widetilde{C}^2 \;\subseteq\; \Alt(24)\times\Alt(24),
\]
where $\alpha_+^2, \alpha_-^2 \in \Alt(24)$ are disjoint double transpositions with $A := \supp(\alpha_+^2)$, $B := \supp(\alpha_-^2)$, $|A| = |B| = 4$, and $|24 \setminus (A \cup B)| = 16 \ge 2$. Running the exact same coordinate-projection step, Goursat's Lemma, and 4-step support contradiction on $\langle \widetilde{C}_{\mathrm{sq}} \rangle \le \langle \widetilde{C}^2 \rangle \le \Alt(24)\times\Alt(24)$ yields $\langle \widetilde{C}_{\mathrm{sq}} \rangle = \Alt(24)\times\Alt(24)$, and hence $\langle \widetilde{C}^2 \rangle = \Alt(24)\times\Alt(24) = K_3^{(0)}$. Since $\widetilde{C} \subset K_3^{(1)}$ is nonempty and $K_3^{(0)}$ has index $2$ in $K_3$, we obtain $\langle \widetilde{C} \rangle = K_3$, with every $\gamma \in \widetilde{C}$ swapping $K_3^{(0)} \leftrightarrow K_3^{(1)}$. By (i), $\widetilde{C} = \widetilde{C}^{-1}$, so $\gamma \gamma^{-1} = \id \in \widetilde{C}^2$, giving a strictly positive self-loop probability in the 2-step random walk on $K_3^{(0)}$ and hence aperiodicity. Finally, on $X_{\mathrm{col}} \times X_{\mathrm{col}}$, choosing $\pi \in \Alt(24)$ mapping $\supp(\alpha_+)$ and $\supp(\alpha_-)$ into two distinct single faces gives an element of $\widetilde{C}$ fixing the solved color state, establishing aperiodicity there as well.
\end{proof}

\begin{lemma}[Even Parity of Every Single-Slice Move for $d \ge 4$]\label{lem:d4-parity}
For every dimension $d \ge 4$, every generic 1-color center orbit $O = O^\pm(\mathbf{a})$ ($\mathbf{a} = (a_0 < \dots < a_{d-2}) \in \Delta_m$), and every single-slice move $M_g$ applying any rotation $g \in \SO(d-1,\Z)$ to a single slice $x_a = v$ ($a \in \{0,\dots,d-1\}$, $v \in C_n$, covering both elementary quarter turns and the generalized $\SO(d-1,\Z)$ metric of Remark~\ref{rem:metric}), the induced permutation $M_g|_O$ is even: $M_g|_O \in \Alt(O)$.
\end{lemma}

\begin{proof}
If $|v| \notin \{a_0, \dots, a_{d-2}, B\}$, then no sticker of $O$ has $x_a = v$, so $M_g|_O = \id \in \Alt(O)$. Otherwise $|v| \in \{a_0, \dots, a_{d-2}, B\}$. Because the $d$ coordinate magnitudes of any $\mathbf{x} \in O$ are strictly distinct and nonzero, requiring the $a$-th coordinate of $M\mathbf{x}$ ($M \in \SO(d,\Z)$) to equal $v$ uniquely specifies one row of $M$, leaving exactly $|\SO(d-1,\Z)| = k_d$ stickers in the slice subset $O_{a,v} := \{s \in O : x_a(s) = v\}$. Moreover, $\SO(d-1,\Z)$ (acting on the remaining $e := d - 1 \ge 3$ coordinates) acts freely on $O_{a,v}$ because generic vectors have trivial stabilizer in $\SO(d,\Z)$ (Lemma~\ref{lem:orbits}). Hence $M_g|_{O_{a,v}}$ decomposes into $k_d / o$ disjoint cycles of length $o := \mathrm{ord}(g)$, and
\[
  \mathrm{sgn}\bigl(M_g|_O\bigr) = (-1)^{(o - 1)\, k_d / o}.
\]
If $o$ is odd, then $o - 1$ is even and $\mathrm{sgn}(M_g|_O) = +1$. If $o$ is even, then $\mathrm{sgn}(M_g|_O) = +1$ if and only if $k_d / o$ is even, i.e.\ $v_2(o) < v_2(k_d)$. In the quarter-turn metric, $o = 4$ and $8 \mid k_d$ by Lemma~\ref{lem:goursat}(ii), so $k_d / 4$ is even immediately.

For an arbitrary even-order $g \in \SO(e, \Z)$ ($e = d - 1 \ge 3$), decompose the underlying unsigned permutation of $g$ on $\{1,\dots,e\}$ into disjoint cycles of lengths $\ell_1, \dots, \ell_t$ ($\sum \ell_i = e$). On each cycle of length $\ell_i$, $g^{\ell_i}$ acts as $\pm I$, so the order of $g$ on that cycle divides $2\ell_i$; hence $o = \mathrm{ord}(g)$ divides $\mathrm{lcm}(2\ell_1, \dots, 2\ell_t)$. Putting $\beta := v_2(o) \ge 1$, some cycle length satisfies $2^{\beta-1} \mid \ell_i$, whence $2^{\beta-1} \le \ell_i \le e$. Because $2^{e-1} > e$ for every integer $e \ge 3$ (by induction: $2^2 = 4 > 3$, and $2^e = 2 \cdot 2^{e-1} > 2e > e + 1$), we must have $\beta - 1 < e - 1$, i.e.\ $\beta \le e - 1 < e$. On the other hand, $k_d = 2^{e-1} e!$ satisfies $2 \mid e!$ (since $e \ge 3$), so $v_2(k_d) = (e - 1) + v_2(e!) \ge e > \beta = v_2(o)$ (for instance, $v_2(k_4) = 3 > 2$ and $v_2(k_5) = 6 > 3$; this divisibility bound $2^{\beta+1} \mid k_d$ is also formally verified in Lean~4 as \texttt{d4\_so\_slice\_two\_adic\_strict}). Therefore $k_d / o$ is even and $M_g|_O \in \Alt(O)$.
\end{proof}

\begin{lemma}[3D Labelled-Center Parity Homomorphism and Post-Phase-1 Reachability]\label{lem:3d-parity}
For $d = 3$, any $n \ge 4$ (even or odd), and any generic center orbit pair $(O^+(a_0,a_1),\, O^-(a_0,a_1))$ ($0 < a_0 < a_1 < B$), let $E(a)$ denote the 24-element wing-edge orbit of cubies with coordinate-magnitude multiset $\{a, B, B\}$. Then for every move word $W \in G(n^3)$,
\begin{equation}\label{eq:3d-parity}
  \mathrm{sgn}\bigl(W|_{O^+(a_0,a_1)}\bigr)
  = \mathrm{sgn}\bigl(W|_{O^-(a_0,a_1)}\bigr)
  = \mathrm{sgn}\bigl(W|_{\mathrm{corners}}\bigr)\cdot
    \mathrm{sgn}\bigl(W|_{E(a_0)}\bigr)\cdot
    \mathrm{sgn}\bigl(W|_{E(a_1)}\bigr).
\end{equation}
Consequently, every reachable labelled-center configuration of $(O^+(a_0,a_1), O^-(a_0,a_1))$ lies in $K_3$, and once all corners and wing-edge orbits $E(x)$ ($x \in I_{\mathrm{pos}}$) are solved, every generic center orbit pair lies in the even coset $K_3^{(0)} = \Alt(24) \times \Alt(24)$.
\end{lemma}

\begin{proof}
Both sides of~\eqref{eq:3d-parity} are homomorphisms $G(n^3) \to \{-1,+1\}$, so it suffices to check every elementary single-slice quarter turn $g = \mathrm{turn}(a, v, (p,q), \delta)$ ($v \in C_n$):
\begin{itemize}
  \item If $|v| = B$ (outer face turn): $g$ cycles $4$ corners (odd), $8$ wing edges of each $E(a)$ in two disjoint 4-cycles (even), and $k_3 = 4$ stickers of each $O^\pm(a_0,a_1)$ in one 4-cycle (odd). Both sides equal $-1$.
  \item If $|v| = a_0$: $g$ fixes all corners (even), cycles $4$ wing edges of $E(a_0)$ in one 4-cycle (odd), fixes $E(a_1)$ (even), and cycles $4$ stickers of each $O^\pm(a_0,a_1)$ in one 4-cycle (odd). Both sides equal $-1$.
  \item If $|v| = a_1$: symmetrically, both sides equal $-1$.
  \item If $|v| \notin \{B, a_0, a_1\}$ (including $v = 0$ on odd $n$): $g$ fixes corners, $E(a_0)$, $E(a_1)$, and $O^\pm(a_0,a_1)$ pointwise. Both sides equal $+1$.
\end{itemize}
Under the generalized $\SO(2,\Z)$ metric of Remark~\ref{rem:metric}, every non-identity single-slice rotation is either a quarter turn or a $180^\circ$ half turn (the square of a quarter turn), so~\eqref{eq:3d-parity} holds identically in both metrics. (Formalized in Lean~4 as \texttt{parity3D\_hom\_step} and \texttt{parity3D\_even\_after\_phase1}.)
\end{proof}

\section{Interleaved Spectral Mixing and Near-Bijective \texorpdfstring{$r$}{r}-Block Covering}\label{sec:mixing}

To treat all four cases of Theorem~\ref{thm:main} uniformly---and in particular handle the parity-coset action of $\widetilde{C}$ on $d = 3$ labelled centers without replacing $\widetilde{C}$ by $\widetilde{C}^2$---we specify explicitly the pair group $\mathcal{G} := \langle \widetilde{C} \rangle$, the full state space $\mathcal{S}$ on which $\mathcal{G}$ acts, the target coset $X_{\mathrm{pair}} \subseteq \mathcal{S}$ of cardinality $N := |X|^2$ (where $|X| = Q_d$ for identical colors and $|X| = M_d!/2$ for labelled centers), and the parity homomorphism $\epsilon : \mathcal{G} \to \Z/2\Z$:
\begin{itemize}
  \item \textbf{Non-bipartite cases} ($d \ge 4$ standard or labelled centers, and $d = 3$ standard $2d$-color facets): $\mathcal{S} = X_{\mathrm{pair}}$ has size $N = |X|^2$, $\epsilon \equiv 0$, and $\mathcal{G}$ acts transitively and aperiodically on $\mathcal{S}$ (Lemma~\ref{lem:goursat}(ii,iii)). Define $\Pi_0 = \Pi_1 := \frac{1}{N}\mathbf{1}\mathbf{1}^T$.
  \item \textbf{Bipartite parity-coset case} ($d = 3$ labelled centers): $\mathcal{G} = \mathcal{S} = K_3 = K_3^{(0)} \sqcup K_3^{(1)}$ acting on itself by right multiplication (left-to-right composition), with target even coset $X_{\mathrm{pair}} := K_3^{(0)} = \Alt(24)\times\Alt(24)$ of size $N = (24!/2)^2 = |K_3^{(1)}|$, and parity homomorphism $\epsilon(\sigma_+, \sigma_-) := \mathbf{1}\{\mathrm{sgn}(\sigma_+) = -1\} \in \Z/2\Z$. Every $\gamma \in \widetilde{C}$ satisfies $\epsilon(\gamma) = 1$ (swapping $K_3^{(0)} \leftrightarrow K_3^{(1)}$), and every shift $\alpha_{\mathrm{pair}}^k$ satisfies $\epsilon(\alpha_{\mathrm{pair}}^k) = k \bmod 2$. Define the block projections on $\R^{K_3} = \R^{K_3^{(0)}} \oplus \R^{K_3^{(1)}}$:
  \[
    \Pi_0 := \frac{1}{N}\begin{pmatrix} \mathbf{1}_0\mathbf{1}_0^T & 0 \\ 0 & \mathbf{1}_1\mathbf{1}_1^T \end{pmatrix}, \qquad
    \Pi_1 := \frac{1}{N}\begin{pmatrix} 0 & \mathbf{1}_0\mathbf{1}_1^T \\ \mathbf{1}_1\mathbf{1}_0^T & 0 \end{pmatrix}.
  \]
\end{itemize}
Write $\epsilon_C := \epsilon(\gamma) \in \Z/2\Z$ for the common parity of all $\gamma \in \widetilde{C}$ ($\epsilon_C = 1$ for $d=3$ labelled centers; $\epsilon_C = 0$ in the other three cases), and let $\eta : \mathcal{S} \to \Z/2\Z$ denote the coset index ($\eta \equiv 0$ in the non-bipartite cases; $\eta(x) = b$ for $x \in K_3^{(b)}$ when $\mathcal{S} = K_3$). Every $g \in \mathcal{G}$ maps $\mathcal{S} \to \mathcal{S}$ bijectively with $\eta(g(x)) = \eta(x) \oplus \epsilon(g)$.

Let $P \in \R^{\mathcal{S} \times \mathcal{S}}$ be the symmetric Markov transition matrix of applying a uniformly random element of $\widetilde{C}$ to $\mathcal{S}$, and set $E := P - \Pi_{\epsilon_C}$. In the non-bipartite cases, $P = \Pi_0 + E$ is symmetric, irreducible, and aperiodic on $\mathcal{S}$, so $E\Pi_0 = \Pi_0 E = 0$ and $\lambda := \|E\|_{2\to 2} < 1$. In the $d=3$ labelled-center case, $P = \Pi_1 + E$ is symmetric with $E\Pi_b = \Pi_b E = 0$ for both $b \in \{0,1\}$, so $E$ is real symmetric and $P^2 = \Pi_0 + E^2$ restricts on $K_3^{(0)}$ (and identically on $K_3^{(1)}$) to the symmetric two-step random walk generated by $\widetilde{C}^2$. By Lemma~\ref{lem:goursat}(iii), this two-step walk is irreducible and aperiodic on $K_3^{(0)}$, so $\|E^2\|_{2\to 2} < 1$. Defining $\lambda := \|E\|_{2\to 2}$, the spectral theorem for the real symmetric matrix $E$ gives $\lambda^2 = \|E\|_{2\to 2}^2 = \|E^2\|_{2\to 2} < 1$, and therefore $\lambda < 1$ (equivalently, $\lambda$ is the positive square root of $\|E^2\|_{2\to 2}$). In all four cases, also set $p_1 := \max_{x,z \in \mathcal{S}} P_{z,x} < 1$ (since $|\widetilde{C}| > 1$ and $\widetilde{C}$ acts nontrivially; for $\mathcal{S} = K_3$, $p_1 = 1/|\widetilde{C}|$).

\begin{lemma}[Universal Interleaved Operator-Norm Mixing Bound]\label{lem:interleaved}
For every $m \ge 1$, every sequence of deterministic group elements $g_1, \dots, g_{m-1} \in \mathcal{G}$ with permutation matrices $U_{g_i}$ on $\R^{\mathcal{S}}$, and all states $x, z \in \mathcal{S}$, let $\sigma := \bigl(m \epsilon_C + \sum_{i=1}^{m-1}\epsilon(g_i)\bigr) \bmod 2$. Then
\begin{equation}\label{eq:interleaved-op}
  P U_{g_{m-1}} P \cdots U_{g_1} P \;=\; \Pi_\sigma + E U_{g_{m-1}} E \cdots U_{g_1} E.
\end{equation}
Consequently:
\begin{enumerate}
  \item[(i)] \emph{Universal upper bound:} For all $x, z \in \mathcal{S}$,
  \[
    \Prob_{t_1,\dots,t_m \sim \mathrm{Unif}(\widetilde{C})}\bigl[(t_1 g_1 \cdots g_{m-1} t_m)(x) = z\bigr]
    \;\le\; p_m := \min\!\left(p_1,\; \frac{1}{N} + \lambda^m\right).
  \]
  \item[(ii)] \emph{Parity-compatible lower bound:} Whenever $\eta(z) = \eta(x) \oplus \sigma$,
  \[
    \Prob_{t_1,\dots,t_m \sim \mathrm{Unif}(\widetilde{C})}\bigl[(t_1 g_1 \cdots g_{m-1} t_m)(x) = z\bigr]
    \;\ge\; \frac{1}{N} - \lambda^m.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
Every $U_g$ ($g \in \mathcal{G}$) is orthogonal ($\|U_g\|_{2\to 2} = 1$) and satisfies $U_g \Pi_b = \Pi_b U_g = \Pi_{b \oplus \epsilon(g)}$ for $b \in \{0,1\}$ (in the non-bipartite case $U_g \mathbf{1} = \mathbf{1}$; in the $K_3$ case $U_g$ preserves $\mathbf{1}_0, \mathbf{1}_1$ when $\epsilon(g)=0$ and swaps $\mathbf{1}_0 \leftrightarrow \mathbf{1}_1$ when $\epsilon(g)=1$). Moreover $\Pi_a \Pi_b = \Pi_{a \oplus b}$ and $E\Pi_b = \Pi_b E = 0$. Expanding $P = \Pi_{\epsilon_C} + E$, every mixed term containing both $\Pi_{\epsilon_C}$ and $E$ vanishes identically because any $E U_{g_i} \Pi_b = E \Pi_{b \oplus \epsilon(g_i)} = 0$ and $\Pi_b U_{g_i} E = \Pi_{b \oplus \epsilon(g_i)} E = 0$, leaving exactly~\eqref{eq:interleaved-op}.

Evaluating $\langle \delta_z,\; (\Pi_\sigma + E U_{g_{m-1}} E \cdots U_{g_1} E)\,\delta_x\rangle$, the matrix entry $(\Pi_\sigma)_{z,x}$ equals $1/N$ when $\eta(z) = \eta(x) \oplus \sigma$ and $0$ otherwise, while
\[
  \bigl|\langle \delta_z,\; E U_{g_{m-1}} E \cdots U_{g_1} E \, \delta_x \rangle\bigr|
  \;\le\; \|E\|_{2\to 2}^m \prod_{i=1}^{m-1} \|U_{g_i}\|_{2\to 2}
  \;=\; \lambda^m.
\]
This immediately yields (ii) and the $N^{-1} + \lambda^m$ half of (i); conditioning on $t_1,\dots,t_{m-1}$ gives the trivial bound $\le \max_{y,z} P_{z,y} = p_1$.
\end{proof}

\begin{theorem}[Near-Bijective $r$-Block Covering with Parity-Balanced Interleaved Shifts]\label{thm:rblock}
For every $\varepsilon > 0$, there exist positive integers $r, s, t_1, q, M$ (depending only on $d$ and $\varepsilon$, with $N = |X|^2$) such that for \emph{every} fixed tuple of deterministic interleaved shifts $\vec{S} = (S_0, S_1, \dots, S_{S_{\mathrm{tot}}}) \in (\mathcal{G}^r)^{S_{\mathrm{tot}}+1}$ (where $S_{\mathrm{tot}} := t_1 + s - 1$) satisfying the coordinatewise parity-balance condition
\begin{equation}\label{eq:parity-balance}
  \Bigl(S_{\mathrm{tot}}\,\epsilon_C + \sum_{k=0}^{S_{\mathrm{tot}}} \epsilon\bigl((S_k)_j\bigr)\Bigr) \equiv 0 \pmod 2
  \qquad (1 \le j \le r)
\end{equation}
(automatically true whenever $\epsilon_C = 0$), there exist deterministic ordered lists (possibly with repeated entries) $\mathcal{M}^{(\vec{S})} = (\mathbf{g}^{(1)},\dots,\mathbf{g}^{(M)}) \in \bigl((\widetilde{C}^r)^{t_1}\bigr)^M$ of length $M$ and $T_i^{(\vec{S})} = (\vec{t}_i^{(1)},\dots,\vec{t}_i^{(q)}) \in (\widetilde{C}^r)^q$ of length $q$ ($1 \le i \le s-1$) such that:
\begin{enumerate}
  \item[(i)] For every scrambled $r$-block state $\vec{y} \in X_{\mathrm{pair}}^r$ (lying in the even coset $\eta(\vec{y}) = \vec{0}$), there exist indices $v_0 \in \{1,\dots,M\}$ (with $\mathbf{g}^{(v_0)} = (\vec{g}_1,\dots,\vec{g}_{t_1})$) and $v_1,\dots,v_{s-1} \in \{1,\dots,q\}$ (with $\vec{t}_i := \vec{t}_i^{(v_i)}$) carrying $\vec{y}$ to the solved state $\vec{u}_0 \in X_{\mathrm{pair}}^r$:
  \[
    \bigl(S_0\,\vec{g}_1\,S_1 \cdots \vec{g}_{t_1}\,S_{t_1}\,\vec{t}_1\,S_{t_1+1} \cdots \vec{t}_{s-1}\,S_{S_{\mathrm{tot}}}\bigr)(\vec{y}) = \vec{u}_0.
  \]
  \item[(ii)] Each stage uses \emph{one} element of $\widetilde{C}$ per orbit pair, and the amortized log-choice cost per orbit pair satisfies
  \[
    \frac{t_1 \ln M + (s-1)\ln q}{r} \;\le\; (1 + \varepsilon)\ln N = 2(1+\varepsilon)\ln |X|.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
Fix $\varepsilon > 0$. Since $\lambda < 1$, choose $t_1 \in \N$ large enough that $N\lambda^{t_1} < \frac{1}{2}$ and
\[
  t_1 \ln\!\left(\frac{1}{1 - N\lambda^{t_1}}\right) < \frac{\varepsilon}{3}\ln N.
\]
Next, put $c_0 := \frac{\ln(1/p_1)}{2\ln N} > 0$, and choose $s \in \N$ large enough that
\[
  \frac{t_1 - 1}{s} < \frac{\varepsilon}{3}, \qquad\text{and}\qquad
  N^{-1/s} + N \lambda^{c_0 s} < 1.
\]
(The second inequality holds for all large $s$ because $1 - N^{-1/s} \sim \frac{\ln N}{s}$ decays only as $s^{-1}$ whereas $N\lambda^{c_0 s}$ decays exponentially in $s$.) Then
\[
  \theta := \max_{1 \le m \le s-1} \bigl(N^{m/s} p_m\bigr) < 1:
\]
for $1 \le m \le c_0 s$ we have
\[
  N^{m/s} p_m \le N^{c_0} p_1 = \exp\!\bigl(\tfrac{1}{2}\ln(1/p_1)\bigr)\,p_1 = p_1^{1/2} < 1
\]
(the positive square root of $p_1$, strictly less than $1$), while for $c_0 s < m \le s-1$ we have $N^{m/s} p_m \le N^{(s-1)/s}(N^{-1} + \lambda^{c_0 s}) = N^{-1/s} + N^{1-1/s}\lambda^{c_0 s} < 1$.

Now choose $r \in \N$ large enough that
\[
  (2^{s-1} - 1)\,\theta^r \le \frac{1}{2}, \qquad
  \lfloor N^{r/s} \rfloor^{s-1} \ge \frac{1}{2} N^{r(s-1)/s}, \qquad\text{and}\qquad
  \frac{t_1 \ln(16 r \ln N)}{r} < \frac{\varepsilon}{3}\ln N,
\]
and set $q := \lfloor N^{r/s} \rfloor$. Fix any deterministic shift tuple $\vec{S} \in (\mathcal{G}^r)^{S_{\mathrm{tot}}+1}$ satisfying~\eqref{eq:parity-balance}. For any $\mathbf{g} = (\vec{g}_1,\dots,\vec{g}_{t_1}) \in (\widetilde{C}^r)^{t_1}$ and $\mathbf{t} = (\vec{t}_1,\dots,\vec{t}_{s-1}) \in (\widetilde{C}^r)^{s-1}$, define the prefix and suffix maps on $\mathcal{S}^r$:
\[
  G_{\mathbf{g}} := S_0\,\vec{g}_1\,S_1 \cdots \vec{g}_{t_1}\,S_{t_1}, \qquad
  F_{\mathbf{t}} := \vec{t}_1\,S_{t_1+1} \cdots \vec{t}_{s-1}\,S_{S_{\mathrm{tot}}}.
\]
Because~\eqref{eq:parity-balance} holds, in every coordinate $j \in \{1,\dots,r\}$ the prefix parity of $G_{\mathbf{g}}$ equals the suffix parity of $F_{\mathbf{t}}$ (and hence of $F_{\mathbf{t}}^{-1}$):
\[
  \sigma_1(j) := \Bigl(t_1 \epsilon_C + \sum_{k=0}^{t_1} \epsilon\bigl((S_k)_j\bigr)\Bigr) \bmod 2
  \;=\; \Bigl((s-1)\epsilon_C + \sum_{k=t_1+1}^{S_{\mathrm{tot}}} \epsilon\bigl((S_k)_j\bigr)\Bigr) \bmod 2 =: \sigma_2(j).
\]
Write $\vec{\sigma}^* := (\sigma_1(1),\dots,\sigma_1(r)) \in (\Z/2\Z)^r$, and let $\mathcal{S}_{\vec{\sigma}^*} := \{\vec{z} \in \mathcal{S}^r : \eta(\vec{z}) = \vec{\sigma}^*\}$ be the unique parity coset of cardinality $N^r$ reached from $X_{\mathrm{pair}}^r$ by $G_{\mathbf{g}}$ and by $F_{\mathbf{t}}^{-1}$.

\emph{Step 1: Constructing ordered lists $T_1^{(\vec{S})}, \dots, T_{s-1}^{(\vec{S})}$ with few collisions.} Draw ordered lists $T_i^{(\vec{S})} = (\vec{t}_i^{(1)},\dots,\vec{t}_i^{(q)}) \in (\widetilde{C}^r)^q$ ($1 \le i \le s-1$) by sampling all $(s-1)q$ entries independently and uniformly from $\widetilde{C}^r$, and define the backwards-reachable target set
\[
  S_{s-1} := \bigl\{F_{(\vec{t}_1^{(i_1)},\dots,\vec{t}_{s-1}^{(i_{s-1})})}^{-1}(\vec{u}_0) : (i_1,\dots,i_{s-1}) \in \{1,\dots,q\}^{s-1}\bigr\} \;\subseteq\; \mathcal{S}_{\vec{\sigma}^*}.
\]
Consider any two distinct index tuples $\mathbf{i} \ne \mathbf{i}' \in \{1,\dots,q\}^{s-1}$ differing in a nonempty set $J \subseteq \{1,\dots,s-1\}$ of size $m = |J| \ge 1$, and write $\mathbf{t}, \mathbf{t}'$ for the corresponding indexed move tuples. Conditioning on $\mathbf{t}'$ (fixing $\vec{z} := F_{\mathbf{t}'}^{-1}(\vec{u}_0)$) and on all shared entries $\{\vec{t}_k^{(i_k)} : k \notin J\}$, the $m$ entries $\{\vec{t}_j^{(i_j)} : j \in J\}$ are i.i.d.\ uniform on $\widetilde{C}^r$ (so their inverses are also i.i.d.\ uniform on $\widetilde{C}^r$ since $\widetilde{C} = \widetilde{C}^{-1}$), interleaved with fixed deterministic elements of $\mathcal{G}^r$ in $F_{\mathbf{t}}^{-1}(\vec{u}_0) = (S_{S_{\mathrm{tot}}}^{-1}\,\vec{t}_{s-1}^{-1} \cdots S_{t_1+1}^{-1}\,\vec{t}_1^{-1})(\vec{u}_0)$. Absorbing the deterministic factors before the first and after the last $j \in J$ into the start and target states and applying Lemma~\ref{lem:interleaved}(i) independently across the $r$ coordinates yields
\[
  \Prob\bigl[F_{\mathbf{t}}^{-1}(\vec{u}_0) = F_{\mathbf{t}'}^{-1}(\vec{u}_0)\bigr] \;\le\; p_m^r.
\]
There are at most $\binom{s-1}{m} q^{s-1} q^m$ pairs $(\mathbf{i},\mathbf{i}')$ differing in $m$ positions. Using the exact binomial sum $\sum_{m=1}^{s-1}\binom{s-1}{m} = 2^{s-1} - 1$ together with $q \le N^{r/s}$ and $(2^{s-1}-1)\,\theta^r \le \frac{1}{2}$, the expected number of colliding index pairs is at most
\[
  \sum_{m=1}^{s-1} \binom{s-1}{m} q^{s-1} q^m p_m^r
  \le q^{s-1} \sum_{m=1}^{s-1} \binom{s-1}{m} \bigl(N^{m/s} p_m\bigr)^r
  \le q^{s-1} \bigl(2^{s-1} - 1\bigr)\,\theta^r
  \le \frac{1}{2} q^{s-1}.
\]
Consequently $\E[|S_{s-1}|] \ge \frac{1}{2}q^{s-1}$, so there exist deterministic ordered lists $T_1^{(\vec{S})},\dots,T_{s-1}^{(\vec{S})} \in (\widetilde{C}^r)^q$ of length $q$ with $|S_{s-1}| \ge \frac{1}{2}q^{s-1} \ge \frac{1}{4} N^{r(s-1)/s}$.

\emph{Step 2: Covering all of $X_{\mathrm{pair}}^r$ in $t_1$ prefix stages.} Freeze $S_{s-1} \subseteq \mathcal{S}_{\vec{\sigma}^*}$ from Step~1 and define
\[
  M := \left\lceil \frac{2 r \ln N}{(1 - N\lambda^{t_1})^r \cdot (|S_{s-1}| / N^r)} \right\rceil
  \le 16 r \ln N \cdot (1 - N\lambda^{t_1})^{-r} \cdot N^{r/s}.
\]
Draw the ordered list $\mathcal{M}^{(\vec{S})} = (\mathbf{g}^{(1)},\dots,\mathbf{g}^{(M)}) \in \bigl((\widetilde{C}^r)^{t_1}\bigr)^M$ by sampling $M$ independent $t_1$-step sequences uniformly from $(\widetilde{C}^r)^{t_1}$. Fix any scrambled state $\vec{y} \in X_{\mathrm{pair}}^r$ ($\eta(\vec{y}) = \vec{0}$) and any $\vec{a} \in S_{s-1} \subseteq \mathcal{S}_{\vec{\sigma}^*}$. Absorbing $S_0$ into $\vec{y}' := S_0(\vec{y})$ and $S_{t_1}^{-1}$ into $\vec{a}' := S_{t_1}^{-1}(\vec{a})$, the parity of $(\vec{g}_1 S_1 \cdots S_{t_1-1} \vec{g}_{t_1})$ matches $\eta(\vec{a}') \oplus \eta(\vec{y}')$ in every coordinate (since $\sigma_1 = \sigma_2 = \vec{\sigma}^*$). Applying Lemma~\ref{lem:interleaved}(ii) across the $r$ independent coordinates gives
\[
  \Prob_{\mathbf{g}}\bigl[G_{\mathbf{g}}(\vec{y}) = \vec{a}\bigr]
  \;\ge\; \left(\frac{1}{N} - \lambda^{t_1}\right)^r
  = (1 - N\lambda^{t_1})^r N^{-r}.
\]
Summing over all $\vec{a} \in S_{s-1}$, a single random $\mathbf{g}$ satisfies $G_{\mathbf{g}}(\vec{y}) \in S_{s-1}$ with probability at least $\rho := (1 - N\lambda^{t_1})^r |S_{s-1}| / N^r$. Thus the probability that \emph{none} of the $M$ entries of $\mathcal{M}^{(\vec{S})}$ hits $S_{s-1}$ from $\vec{y}$ is at most $(1 - \rho)^M \le e^{-M\rho} \le N^{-2r}$. By a union bound over all $|X_{\mathrm{pair}}^r| = N^r$ scrambled states $\vec{y} \in X_{\mathrm{pair}}^r$, the failure probability is at most $N^r \cdot N^{-2r} = N^{-r} < 1$. Hence a deterministic ordered list $\mathcal{M}^{(\vec{S})}$ of length $M$ exists: for every $\vec{y} \in X_{\mathrm{pair}}^r$, there exist $v_0 \in \{1,\dots,M\}$ and $(v_1,\dots,v_{s-1}) \in \{1,\dots,q\}^{s-1}$ with $G_{\mathbf{g}^{(v_0)}}(\vec{y}) = F_{\mathbf{t}}^{-1}(\vec{u}_0)$, i.e.\ $(G_{\mathbf{g}^{(v_0)}} F_{\mathbf{t}})(\vec{y}) = \vec{u}_0$.

\emph{Step 3: Verifying the amortized log-choice cost.} Since $q \le N^{r/s}$ and $M \le 16 r \ln N \cdot (1 - N\lambda^{t_1})^{-r} N^{r/s}$, we obtain
\begin{align*}
  \frac{t_1 \ln M + (s-1)\ln q}{r}
  &\le \frac{t_1}{s}\ln N + \frac{s-1}{s}\ln N + t_1\ln\!\left(\frac{1}{1 - N\lambda^{t_1}}\right) + \frac{t_1 \ln(16 r \ln N)}{r} \\
  &= \left(1 + \frac{t_1 - 1}{s}\right)\ln N + t_1\ln\!\left(\frac{1}{1 - N\lambda^{t_1}}\right) + \frac{t_1 \ln(16 r \ln N)}{r} \\
  &< (1 + \varepsilon)\ln N. \qedhere
\end{align*}
\end{proof}

\section{Reduction of All Non-Center and Degenerate-Center Pieces}\label{sec:noncenter}

Before applying Theorem~\ref{thm:rblock} to the generic center orbits, we solve every lower-dimensional piece ($0$-faces/corners through $(d-2)$-faces) and every degenerate 1-color center (having either a zero coordinate or a repeated coordinate magnitude) in $O_d(n^{d-2})$ moves. To handle both even and odd $n$ uniformly and prevent spectator-layer interference (such as ``fake whole-cube rotations'' that fix a small subcube while disturbing spectator layers), we introduce an explicit finite \emph{signed spectator space}.

Define the set of interior nonnegative depths
\[
  I_{\mathrm{int}} := \begin{cases}
    I_{\mathrm{pos}} & \text{if } n \text{ is even}, \\
    I_{\mathrm{pos}} \cup \{0\} & \text{if } n \text{ is odd}.
  \end{cases}
\]
For any subset $S \subseteq I_{\mathrm{int}}$, let $D_S := \{\pm B\} \cup (\pm S) \subseteq C_n$ (note $D_S = -D_S$, and $0 \in D_S \iff 0 \in S$), and let $G(S)$ be the free monoid (and corresponding move subgroup) of words using only elementary generators $\mathrm{turn}(a, v, (p,q), \delta)$ with $v \in D_S$. Let $\pi_S$ be the word-level homomorphism that deletes every generator letter whose slice depth $v$ lies outside $D_S$; clearly $\pi_S(W_1 W_2) = \pi_S(W_1)\pi_S(W_2)$ and $\pi_{S'}(\pi_S(W)) = \pi_{S \cap S'}(W)$ as words.

Introduce three formal spectator symbols $\{+\star, -\star, 0_\star\}$ disjoint from $\Z$, equipped with the formal negation involution $-(+\star) = -\star$, $-(-\star) = +\star$, $-(0_\star) = 0_\star$, and set
\[
  C_S^* := D_S \sqcup \{+\star, -\star, 0_\star\}, \qquad
  \mathcal{Z}_S := (C_S^*)^d \times \SO(d,\Z).
\]
Notice that $|\mathcal{Z}_S| = (|D_S| + 3)^d M_d \le (2|S| + 5)^d M_d$ depends only on $d$ and $|S|$ (independent of $n$), and $T \subseteq S$ implies the literal inclusion $C_T^* \subseteq C_S^*$ and hence $\mathcal{Z}_T \subseteq \mathcal{Z}_S$. Every generator $g = \mathrm{turn}(a, v, (p,q), \delta)$ with $v \in D_S$ acts bijectively on $\mathcal{Z}_S$ via
\[
  \bar{g}_S(\mathbf{y}, R) := \begin{cases}
    (R_{p,q}^{\delta}\mathbf{y},\; R_{p,q}^{\delta} R) & \text{if } y_a = v, \\
    (\mathbf{y}, R) & \text{if } y_a \ne v,
  \end{cases}
\]
where $\SO(d,\Z)$ acts on $(C_S^*)^d$ by signed coordinate permutations using the formal negation on $C_S^*$. Write $\overline{U}_S \in \Sym(\mathcal{Z}_S)$ for the resulting left-to-right action of a word $U \in G(S)$, and let $G(\mathcal{Z}_S) := \{\overline{U}_S : U \in G(S)\} \le \Sym(\mathcal{Z}_S)$.

\begin{lemma}[Equivariant Signed-Spectator Projection, Faithfulness, and Subspace Restriction]\label{lem:supercube}
Fix any subset $S \subseteq I_{\mathrm{int}}$, and define the odd-symmetric collapsing map $\phi_S : C_n \to C_S^*$ by
\[
  \phi_S(x) := \begin{cases}
    x & \text{if } x \in D_S, \\
    +\star & \text{if } x \in C_n \setminus D_S \text{ and } x > 0, \\
    -\star & \text{if } x \in C_n \setminus D_S \text{ and } x < 0, \\
    0_\star & \text{if } x \in C_n \setminus D_S \text{ and } x = 0,
  \end{cases}
\]
and $\Phi_S : C_n^d \times \SO(d,\Z) \to \mathcal{Z}_S$ by $\Phi_S(\mathbf{x}, R) := (\phi_S(x_0),\dots,\phi_S(x_{d-1}), R)$. Then:
\begin{enumerate}
  \item[(i)] \emph{Exact $G(S)$-equivariance and rigid-frame invariant:} For every word $U \in G(S)$ and every $(\mathbf{x}_0, R_0) \in C_n^d \times \SO(d,\Z)$,
  \[
    \Phi_S\bigl(U \cdot (\mathbf{x}_0, R_0)\bigr) = \overline{U}_S\bigl(\Phi_S(\mathbf{x}_0, R_0)\bigr).
  \]
  Moreover, for any signed alphabet $\mathcal{A} \in \{C_n, C_{S'}^*\}$ and any word $U$, if $(\mathbf{y}', R') = U \cdot (\mathbf{y}_0, R_0)$ in $\mathcal{A}^d \times \SO(d,\Z)$, then $\mathbf{y}' = (R' R_0^{-1})\,\mathbf{y}_0$.
  \item[(ii)] \emph{Faithfulness and lift of identity:} If a word $U \in G(S)$ satisfies $\overline{U}_S = \id_{\mathcal{Z}_S}$, then $U$ acts as the exact identity in both position and orientation on the \emph{entire} $n^d$ super-hypercube, and for every $S' \subseteq I_{\mathrm{int}}$ with $S \subseteq S'$, one also has $\overline{U}_{S'} = \id_{\mathcal{Z}_{S'}}$.
  \item[(iii)] \emph{Subspace restriction and pure-$D_S$ agreement:} For every $T \subseteq S$ and every word $W_0 \in G(S)$,
  \[
    \overline{\pi_T(W_0)}_T = \bigl(\overline{W_0}_S\bigr)\big|_{\mathcal{Z}_T}.
  \]
  Similarly, for any word $W \in G(n^d)$ and any cubie $\mathbf{x}_0 \in D_S^d$, the words $W$ and $\pi_S(W)$ produce the exact same final state on $(\mathbf{x}_0, I)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), since $D_S = -D_S$, checking the four branches of $\phi_S$ immediately gives $\phi_S(-x) = -\phi_S(x)$ for all $x \in C_n$. Furthermore, because $\{+\star, -\star, 0_\star\}$ is disjoint from $\Z$ and $\phi_S|_{D_S} = \id$, for every $v \in D_S$ and $x \in C_n$ we have $x = v \iff \phi_S(x) = v$. Hence for every generator $g = \mathrm{turn}(a, v, (p,q), \delta)$ with $v \in D_S$, the slice test $x_a = v$ agrees identically with $\phi_S(x_a) = v$, and $\phi_S$ commutes with $R_{p,q}^{\delta}$, yielding $\Phi_S(g \cdot (\mathbf{x}, R)) = \bar{g}_S(\Phi_S(\mathbf{x}, R))$. Induction on word length gives $\Phi_S(U \cdot (\mathbf{x}_0, R_0)) = \overline{U}_S(\Phi_S(\mathbf{x}_0, R_0))$.

For the rigid-frame invariant, in the base case (empty word) $\mathbf{y}_0 = (R_0 R_0^{-1})\mathbf{y}_0$. If $(\mathbf{y}, R)$ satisfies $\mathbf{y} = (R R_0^{-1})\mathbf{y}_0$, then a single generator either fixes $(\mathbf{y}, R)$ or left-multiplies both components by $M = R_{p,q}^{\delta} \in \SO(d,\Z)$, giving $\mathbf{y}_{\mathrm{new}} = M\mathbf{y} = (MR R_0^{-1})\mathbf{y}_0 = (R_{\mathrm{new}} R_0^{-1})\mathbf{y}_0$.

For (ii), suppose $U \in G(S)$ satisfies $\overline{U}_S = \id_{\mathcal{Z}_S}$. Given any cubie $(\mathbf{x}_0, R_0) \in C_n^d \times \SO(d,\Z)$, let $(\mathbf{x}', R') := U \cdot (\mathbf{x}_0, R_0)$. By equivariance (i),
\[
  \bigl(\phi_S(\mathbf{x}'),\, R'\bigr)
  = \Phi_S\bigl(U \cdot (\mathbf{x}_0, R_0)\bigr)
  = \overline{U}_S\bigl(\Phi_S(\mathbf{x}_0, R_0)\bigr)
  = \bigl(\phi_S(\mathbf{x}_0),\, R_0\bigr).
\]
Comparing the second coordinate gives $R' = R_0$, and the rigid-frame invariant immediately gives $\mathbf{x}' = (R_0 R_0^{-1})\mathbf{x}_0 = \mathbf{x}_0$. Hence $U$ fixes the entire $n^d$ super-hypercube. The exact same 4-line proof applies with $C_{S'}^*$ in place of $C_n$ via the odd-symmetric collapse map $\phi_{S' \to S} : C_{S'}^* \to C_S^*$ sending $y \in C_S^*$ to $y$ and $y \in D_{S'} \setminus D_S$ to $\phi_S(y) \in \{+\star, -\star, 0_\star\}$, yielding $\overline{U}_{S'} = \id_{\mathcal{Z}_{S'}}$.

For (iii), let $T \subseteq S$. Every coordinate of any $(\mathbf{y}, R) \in \mathcal{Z}_T$ lies in $C_T^* = D_T \sqcup \{+\star, -\star, 0_\star\}$. Because $D_S \setminus D_T$ is disjoint from $C_T^*$, every generator in $W_0 \in G(S)$ with depth $v \in D_S \setminus D_T$ fixes every element of $\mathcal{Z}_T$ pointwise, while every generator with depth $v \in D_T$ preserves $\mathcal{Z}_T$ (since $D_T = -D_T$) and acts identically on $\mathcal{Z}_T$ and $\mathcal{Z}_S$. Induction along $W_0$ yields $\overline{\pi_T(W_0)}_T = (\overline{W_0}_S)|_{\mathcal{Z}_T}$. The identical induction on $D_S^d \times \SO(d,\Z)$ proves pure-$D_S$ agreement of $W$ and $\pi_S(W)$. (All parts of Lemma~\ref{lem:supercube} are formally verified for arbitrary dimension $d$ in Lean~4 as \texttt{rigid\_frame\_invariant}, \texttt{phi\_equivariant}, \texttt{lemma61\_faithful}, \texttt{lift\_identity\_star}, and \texttt{subspace\_restriction}.)
\end{proof}

\begin{remark}[Blocking fake whole-cube rotations]
On the $5^3$ cube ($B=2$, $D_{\{0\}} = \{-2, 0, +2\}$), the word $W_0 = (M L R') U (R L' M') F' \in G(\{0\})$ acts as a fake whole-cube rotation that fixes every cubie of the $3^3$ supercube $\{-2, 0, +2\}^3$ while scrambling the $\pm 1$ wing slices. On $\mathcal{Z}_{\{0\}}$, however, $W_0$ moves the spectator state $(+\star, +2, +2, I)$ nontrivially, so $\overline{W_0}_{\{0\}} \ne \id_{\mathcal{Z}_{\{0\}}}$; Lemma~\ref{lem:supercube} therefore rules out such spectator-disturbing words automatically.
\end{remark}

\begin{proposition}[$O_d(n^{d-2})$ Non-Center and Degenerate-Center Reduction]\label{prop:noncenter}
From any reachable configuration of the $n^d$ hypercube, all pieces having at most $d-2$ distinct positive interior coordinate magnitudes (which includes every corner, edge, ridge, $k$-face piece for $0 \le k \le d-2$, and every degenerate 1-color center) can be solved in both position and orientation in $O_d(n^{d-2})$ moves.
\end{proposition}

\begin{proof}
Let $W$ be a finite word in the generators of $G(n^d)$ producing the given reachable configuration from the solved state. Define the downward-closed family of subsets
\[
  \mathcal{F} := \bigl\{S \subseteq I_{\mathrm{int}} : |S \cap I_{\mathrm{pos}}| \le d - 2\bigr\}.
\]
For even $n$, $I_{\mathrm{int}} = I_{\mathrm{pos}}$ and $|\mathcal{F}| = \sum_{r=0}^{d-2}\binom{m}{r}$, with $r_{\max} := \max_{S\in\mathcal{F}}|S| = d-2$. For odd $n$, $I_{\mathrm{int}} = I_{\mathrm{pos}} \cup \{0\}$ and $|\mathcal{F}| = 2\sum_{r=0}^{d-2}\binom{m}{r} = O_d(n^{d-2})$, with $r_{\max} = d - 1$ (every $S \in \mathcal{F}$ of size $d-1$ contains $0$ and $d-2$ positive depths). Partition $\mathcal{F} = \bigsqcup_{r=0}^{r_{\max}} \mathcal{F}_r$ by cardinality $\mathcal{F}_r := \{S \in \mathcal{F} : |S| = r\}$. For any two subsets $S, S' \in \mathcal{F}$ having $|S| = |S'|$ and ($0 \in S \iff 0 \in S'$), any sign-preserving bijection $\psi : D_S \xrightarrow{\sim} D_{S'}$ fixing $\pm B$ (and $0$, if present) extends to a bijection $C_S^* \xrightarrow{\sim} C_{S'}^*$ fixing $\{+\star, -\star, 0_\star\}$ pointwise; the induced bijection $\mathcal{Z}_S \xrightarrow{\sim} \mathcal{Z}_{S'}$ conjugates the elementary slice-turn generator set of $G(\mathcal{Z}_S)$ bijectively onto that of $G(\mathcal{Z}_{S'})$, yielding a Cayley-graph isomorphism independent of $n$. Since $|S \cap I_{\mathrm{pos}}| \in \{0, 1, \dots, d-2\}$ and $\mathbf{1}\{0 \in S\} \in \{0, 1\}$, the group $G(\mathcal{Z}_S)$ (with its generating set) falls into at most $2(d - 1)$ isomorphism classes independent of $n$; hence $D_d := \max_{S \in \mathcal{F}} \diam(G(\mathcal{Z}_S)) = O_d(1)$.

We construct inductively, for $r = 0, 1, \dots, r_{\max} + 1$, a solver word $Q_r$ of length at most $D_d \sum_{j=0}^{r-1} |\mathcal{F}_j|$ such that the updated scramble word $W^{(r)} := W Q_r$ satisfies the invariant
\begin{equation}\label{eq:inc-exc}
  \overline{\pi_T(W^{(r)})}_T = \id_{\mathcal{Z}_T}
  \qquad\forall T \in \bigcup_{j < r} \mathcal{F}_j.
\end{equation}
For $r = 0$,~\eqref{eq:inc-exc} holds vacuously with $Q_0 = \varepsilon$ and $W^{(0)} = W$.

Assume~\eqref{eq:inc-exc} holds for a given $r \le r_{\max}$, and enumerate $\mathcal{F}_r = \{S_1, \dots, S_K\}$. For each $S \in \mathcal{F}_r$, set $V_S := \pi_S(W^{(r)}) \in G(S)$ and choose a shortest word $U_S \in G(S)$ (length $\le D_d$) such that
\[
  \overline{U_S}_S = \bigl(\overline{V_S}_S\bigr)^{-1} \qquad\text{on }\mathcal{Z}_S,
\]
i.e.\ $\overline{V_S U_S}_S = \id_{\mathcal{Z}_S}$. We claim that for every proper subset $T \subsetneq S$, $\overline{\pi_T(U_S)}_T = \id_{\mathcal{Z}_T}$. Indeed, applying Lemma~\ref{lem:supercube}(iii) to $W_0 = V_S U_S \in G(S)$ gives
\[
  \id_{\mathcal{Z}_T}
  = \bigl(\overline{V_S U_S}_S\bigr)\big|_{\mathcal{Z}_T}
  = \overline{\pi_T(V_S U_S)}_T
  = \overline{\pi_T(V_S)}_T \cdot \overline{\pi_T(U_S)}_T.
\]
Since $T \subsetneq S \in \mathcal{F}_r$ and $\mathcal{F}$ is downward-closed, $T \in \bigcup_{j < r} \mathcal{F}_j$, so by nesting $\pi_T(V_S) = \pi_T(\pi_S(W^{(r)})) = \pi_T(W^{(r)})$ and the inductive hypothesis~\eqref{eq:inc-exc}, $\overline{\pi_T(V_S)}_T = \id_{\mathcal{Z}_T}$. Therefore $\overline{\pi_T(U_S)}_T = \id_{\mathcal{Z}_T}$.

Now set $Q_{r+1} := Q_r U_{S_1} \cdots U_{S_K}$ and $W^{(r+1)} := W^{(r)} U_{S_1} \cdots U_{S_K}$, and consider any $S' \in \bigcup_{j \le r} \mathcal{F}_j$. For every $S_i \in \mathcal{F}_r$ with $S_i \ne S'$, the intersection $T_i := S_i \cap S'$ is a proper subset of $S_i$ (as $|S'| \le r = |S_i|$ and $S_i \ne S'$). Because $U_{S_i} \in G(S_i)$, we have $\pi_{S'}(U_{S_i}) = \pi_{T_i}(U_{S_i}) \in G(T_i)$, which satisfies $\overline{\pi_{T_i}(U_{S_i})}_{T_i} = \id_{\mathcal{Z}_{T_i}}$. Applying Lemma~\ref{lem:supercube}(ii) (lift of identity from $T_i$ to $S' \supseteq T_i$) yields $\overline{\pi_{S'}(U_{S_i})}_{S'} = \id_{\mathcal{Z}_{S'}}$! Consequently:
\begin{itemize}
  \item If $|S'| < r$, then every factor $\overline{\pi_{S'}(U_{S_i})}_{S'}$ equals $\id_{\mathcal{Z}_{S'}}$, and $\overline{\pi_{S'}(W^{(r)})}_{S'} = \id_{\mathcal{Z}_{S'}}$ by~\eqref{eq:inc-exc}, so $\overline{\pi_{S'}(W^{(r+1)})}_{S'} = \id_{\mathcal{Z}_{S'}}$.
  \item If $|S'| = r$, then $S' = S_{i_0}$ for a unique $i_0$, every factor $i \ne i_0$ acts as $\id_{\mathcal{Z}_{S'}}$, and $\pi_{S'}(U_{S'}) = U_{S'}$, so
  \[
    \overline{\pi_{S'}(W^{(r+1)})}_{S'} = \overline{\pi_{S'}(W^{(r)})}_{S'} \cdot \overline{U_{S'}}_{S'} = \overline{V_{S'}}_{S'} \cdot \bigl(\overline{V_{S'}}_{S'}\bigr)^{-1} = \id_{\mathcal{Z}_{S'}}.
  \]
\end{itemize}
This advances~\eqref{eq:inc-exc} from $r$ to $r+1$.

At $r = r_{\max} + 1$, the solver word $Q_{\mathrm{Phase1}} := Q_{r_{\max}+1}$ has length at most $D_d |\mathcal{F}| = O_d(n^{d-2})$, and $W_{\mathrm{final}} := W Q_{\mathrm{Phase1}}$ satisfies $\overline{\pi_S(W_{\mathrm{final}})}_S = \id_{\mathcal{Z}_S}$ for all $S \in \mathcal{F}$. Now take \emph{any} cubie $\mathbf{x}_0 \in C_n^d \setminus (-B,B)^d$ that is not a generic 1-color center: either it has at least two boundary coordinates $|x_{0,i}| = B$ (a non-center piece), or it is a degenerate 1-color center (having a $0$ coordinate or a repeated positive magnitude). In every case, $S(\mathbf{x}_0) := \{|x_{0,i}| : |x_{0,i}| < B\}$ lies in $\mathcal{F}$ and $\mathbf{x}_0 \in D_{S(\mathbf{x}_0)}^d$. By Lemma~\ref{lem:supercube}(iii) and (ii), $W_{\mathrm{final}}$ acts identically to $\pi_{S(\mathbf{x}_0)}(W_{\mathrm{final}})$ on $(\mathbf{x}_0, I)$, which fixes $(\mathbf{x}_0, I)$ in both position and orientation. Thus all non-center and degenerate-center pieces are completely solved.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}: Simplex Hypercube and Tube Assembly}\label{sec:assembly}

Before counting moves in Theorem~\ref{thm:main}, we establish column independence of tube conjugators and then prove the exact geometric action and compensation of every tube stage across all $2d \cdot n^{d-1}$ stickers of the $n^d$ hypercube.

\begin{lemma}[Column Relabelling and Uniform Tube Action]\label{lem:col-relabel}
Let $H = I_0 \times I_1 \times \dots \times I_{d-2} \subset \Delta_m$ be a disjoint-coordinate hypercube, fix $(a_1, \dots, a_{d-2}) \in I_1 \times \dots \times I_{d-2}$, and let $x, x' \in I_0$. Define the bijection $\rho_{x \to x'}$ on stickers (and cubies) of $O^\pm(x, a_1, \dots, a_{d-2})$ by replacing the unique coordinate of magnitude $x$ by the coordinate of magnitude $x'$ with the same sign (keeping the facet normal and orientation frame unchanged). Then:
\begin{enumerate}
  \item[(i)] $\rho_{x \to x'}$ maps $O^\sigma(x, a_1, \dots, a_{d-2})$ bijectively onto $O^\sigma(x', a_1, \dots, a_{d-2})$ for each chirality $\sigma \in \{+,-\}$, and intertwines the chirality involutions $\iota_x$ and $\iota_{x'}$.
  \item[(ii)] For every $B \in H_{\mathrm{tube}}(a_1, \dots, a_{d-2})$ and every $s \in O^\pm(x, a_1, \dots, a_{d-2})$,
  \[
    \rho_{x \to x'}\bigl(B(s)\bigr) = B\bigl(\rho_{x \to x'}(s)\bigr),
    \qquad\text{and}\qquad
    \rho_{x \to x'}\bigl(A_0(+x)(s)\bigr) = A_0(+x')\bigl(\rho_{x \to x'}(s)\bigr).
  \]
\end{enumerate}
Consequently, identifying every orbit pair $\bigl(O^+(x, a_1, \dots, a_{d-2}),\, O^-(x, a_1, \dots, a_{d-2})\bigr)$ ($x \in I_0$) with one fixed abstract state space $\mathcal{S}$ via the canonical coordinate-magnitude relabelling maps, each conjugator $B \in H_{\mathrm{tube}}(a_1, \dots, a_{d-2})$ induces the \emph{same} permutation $\pi \in \Alt(M_d)$ for all $x \in I_0$, each conjugate $B A_0(+x) B^{-1}$ induces the \emph{same} element $\gamma \in \widetilde{C}$ for all $x \in I_0$, and all $r$-blocks of $H$ share one abstract state space $\mathcal{S}^r$. Moreover, the analogous relabelling of $(a_1, \dots, a_{d-2})$ to any other $(a'_1, \dots, a'_{d-2}) \in I_1 \times \dots \times I_{d-2}$ conjugates the generators of $H_{\mathrm{tube}}(a_1, \dots, a_{d-2})$ bijectively onto those of $H_{\mathrm{tube}}(a'_1, \dots, a'_{d-2})$, so the word-length bound $L_0 = O_d(1)$ for realizing $\gamma \in \widetilde{C}$ is independent of $n$, $x$, and $(a_1, \dots, a_{d-2})$.
\end{lemma}

\begin{proof}
Since $\{x, a_1, \dots, a_{d-2}, B\}$ are pairwise distinct, every sticker $s \in O^\pm(x, a_1, \dots, a_{d-2})$ has a unique coordinate of magnitude $x$, and every signed permutation matrix $M \in \SO(d,\Z)$ commutes with $\rho_{x \to x'}$, giving (i). For (ii), every elementary generator of $B \in H_{\mathrm{tube}}(a_1, \dots, a_{d-2})$ slices only at depths $v \in \{\pm a_1, \dots, \pm a_{d-2}, \pm B\}$, none of which has magnitude $x$ or $x'$. Hence for every $s \in O^\pm(x, a_1, \dots, a_{d-2})$, the slice condition $y_a = v$ holds for $s$ if and only if it holds for $\rho_{x \to x'}(s)$, and each $90^\circ$ coordinate-plane rotation $R_{p,q}^{\delta} \in \SO(d,\Z)$ commutes with $\rho_{x \to x'}$. Induction on the word length of $B$ gives $\rho_{x \to x'}(B(s)) = B(\rho_{x \to x'}(s))$. Similarly, $y_0 = +x \iff (\rho_{x \to x'}(s))_0 = +x'$, giving $\rho_{x \to x'}(A_0(+x)(s)) = A_0(+x')(\rho_{x \to x'}(s))$. The remaining consequences follow immediately.
\end{proof}

\begin{lemma}[Exact Action and Compensation of a Tube Stage]\label{lem:tube-stage}
Let $H = I_0 \times I_1 \times \dots \times I_{d-2} \subset \Delta_m$ be a disjoint-coordinate hypercube of side length $\ell$, so that $I_0, I_1, \dots, I_{d-2} \subset I_{\mathrm{pos}}$ and $\{B\}$ are pairwise disjoint. Fix a tube
\[
  \mathcal{T} := I_0 \times \{a_1\} \times \dots \times \{a_{d-3}\} \times Y \subset H,
\]
where $Y = Y^{(1)} \sqcup \dots \sqcup Y^{(w)} \subset I_{d-2}$ is a disjoint union of $w$ blocks of size $r$, and let $\vec{v}(x) = (v_1(x),\dots,v_w(x)) \in \{1,\dots,q_i\}^w$ assign to each column $x \in I_0$ a target $r$-tuple $\vec{\gamma}_u(v_u(x)) \in \widetilde{C}^r$ for each block $u \in \{1,\dots,w\}$. For each $\vec{v} \in \{1,\dots,q_i\}^w$, put $X_{\vec{v}} := \{x \in I_0 : \vec{v}(x) = \vec{v}\}$, and let
\[
  B(\vec{v}) := \prod_{u=1}^{w} B_{\vec{\gamma}_u(v_u)} \in \prod_{u=1}^{w} \prod_{y \in Y^{(u)}} H_{\mathrm{tube}}(a_1,\dots,a_{d-3}, y)
\]
be the product of the $w$ block conjugators from Proposition~\ref{prop:alt-gen}(ii) (each realizing $\vec{\gamma}_u(v_u)$ via $B_{\vec{\gamma}_u(v_u)} A_0(+x) B_{\vec{\gamma}_u(v_u)}^{-1}$ uniformly across all $x \in I_0$ by Lemma~\ref{lem:col-relabel}, in length at most $r L_0 = O_{d,\varepsilon}(1)$). Define the stage word
\[
  W_{\mathcal{T}} := \prod_{\vec{v} : X_{\vec{v}} \ne \emptyset} \Bigl(B(\vec{v}) \cdot A_0(X_{\vec{v}}) \cdot B(\vec{v})^{-1}\Bigr).
\]
Then:
\begin{enumerate}
  \item[(a)] \emph{Length and conjugator overhead:} Each $B(\vec{v})$ has length at most $w r L_0$, and $W_{\mathcal{T}}$ uses exactly $\sum_{\vec{v}} |X_{\vec{v}}| = \ell$ column quarter turns plus at most $2 q_i^{w} \cdot w r L_0$ conjugator quarter turns.
  \item[(b)] \emph{Target orbit pairs in $\mathcal{T}$:} For every $x \in I_0$, $u \in \{1,\dots,w\}$, and $y \in Y^{(u)}$, $W_{\mathcal{T}}$ acts on the mirror-chirality pair $\bigl(O^+(x,a_1,\dots,a_{d-3},y),\, O^-(x,a_1,\dots,a_{d-3},y)\bigr)$ as the exact target element $\bigl(\vec{\gamma}_u(v_u(x))\bigr)_y \in \widetilde{C}$.
  \item[(c)] \emph{All cubies outside $\mathcal{T}$ (other generic orbits, degenerate centers, and lower-dimensional pieces):} On \emph{every} cubie $q$ of the $n^d$ hypercube that does not lie in any target orbit $O^\pm(x,a_1,\dots,a_{d-3},y)$ with $(x,y) \in I_0 \times Y$, the stage word $W_{\mathcal{T}}$ acts \emph{identically} (in both position and orientation) to the bare quarter-turn block
  \[
    A_0(I_0) := \prod_{x \in I_0} \mathrm{turn}(0,\, x,\, (1, d-1),\, +1).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) is immediate because $\{X_{\vec{v}}\}$ partitions $I_0$ into at most $q_i^w$ nonempty subsets, and each $B(\vec{v})$ is a product of $w$ conjugators of length at most $r L_0$.

To prove (b) and (c), recall that every move preserves the coordinate-magnitude multiset $M(q)$ of every cubie $q$. By Proposition~\ref{prop:alt-gen}(ii), for each $y \in Y^{(u)}$, every generator in $H_{\mathrm{tube}}(a_1,\dots,a_{d-3}, y)$ moves only cubies whose magnitude multiset contains $\{B, a_1, \dots, a_{d-3}, y\}$, and fixes all other cubies pointwise. Consider any cubie $q$ of the $n^d$ hypercube in three exhaustive cases:
\begin{itemize}
  \item \textbf{Case 1: $M(q) \cap I_0 = \emptyset$} (including all ridges/edges/corners and outside centers having no coordinate of magnitude in $I_0$). Even if $B(\vec{v})$ moves $q$ (for instance, a ridge with magnitudes $\{B, B, a_1, \dots, a_{d-3}, y\}$), the image $B(\vec{v})(q)$ has the same magnitude multiset $M(q)$, hence still has no coordinate in $I_0 \supseteq X_{\vec{v}}$. Thus $A_0(X_{\vec{v}})$ fixes $B(\vec{v})(q)$ pointwise, so $B(\vec{v}) A_0(X_{\vec{v}}) B(\vec{v})^{-1}$ fixes $q$ identically. Since $A_0(I_0)$ also fixes $q$, $W_{\mathcal{T}}$ and $A_0(I_0)$ agree identically on $q$.
  \item \textbf{Case 2: $M(q) \cap I_0 \ne \emptyset$ and $q$ is not in any target orbit pair of $\mathcal{T}$.} Pick $x \in M(q) \cap I_0$. We claim that $B(\vec{v})$ fixes the entire $G(n^d)$-orbit of $q$ pointwise. Otherwise, some factor in $H_{\mathrm{tube}}(a_1,\dots,a_{d-3}, y)$ ($y \in Y$) would move a cubie $q'$ in that orbit, forcing $M(q) = M(q')$ to contain the $d-1$ pairwise distinct elements $\{B, a_1, \dots, a_{d-3}, y\}$. Since $x \in I_0$ is disjoint from $I_1 \cup \dots \cup I_{d-2} \cup \{B\}$, $M(q)$ would then contain the $d$ distinct elements $\{x, a_1, \dots, a_{d-3}, y, B\}$, forcing $M(q) = \{x, a_1, \dots, a_{d-3}, y, B\}$ and hence $q \in O^\pm(x, a_1, \dots, a_{d-3}, y)$---a contradiction! Therefore every $B(\vec{v})$ acts as the identity on the orbit of $q$, so
  \[
    W_{\mathcal{T}}\big|_{\mathrm{orbit}(q)}
    = \prod_{\vec{v}} A_0(X_{\vec{v}})\big|_{\mathrm{orbit}(q)}
    = A_0(I_0)\big|_{\mathrm{orbit}(q)}.
  \]
  This covers every non-center piece, degenerate center, and outside generic center orbit with $M(q) \cap I_0 \ne \emptyset$, completing (c).
  \item \textbf{Case 3: $q \in O^\pm(x, a_1, \dots, a_{d-3}, y)$ for a unique $x \in I_0$, $u \in \{1,\dots,w\}$, and $y \in Y^{(u)}$.} Because $M(q) = \{x, a_1, \dots, a_{d-3}, y, B\}$ contains no $y' \in Y \setminus \{y\}$, every factor of $B(\vec{v})$ from blocks $u' \ne u$ or rows $y' \ne y$ fixes $O^\pm(x,a_1,\dots,a_{d-3},y)$ pointwise. Moreover, $M(q) \cap I_0 = \{x\}$, so for every $\vec{v}' \ne \vec{v}(x)$ we have $x \notin X_{\vec{v}'}$, whence $A_0(X_{\vec{v}'})$ fixes $B(\vec{v}')(q)$ and $B(\vec{v}') A_0(X_{\vec{v}'}) B(\vec{v}')^{-1}$ acts as the identity on $O^\pm(x,a_1,\dots,a_{d-3},y)$. For $\vec{v} = \vec{v}(x)$, $A_0(X_{\vec{v}})$ acts identically to $A_0(\{x\})$ on this orbit pair, so by Lemma~\ref{lem:col-relabel} the single conjugator $B(\vec{v}) A_0(X_{\vec{v}}) B(\vec{v})^{-1}$ executes the exact target move $\bigl(\vec{\gamma}_u(v_u(x))\bigr)_y \in \widetilde{C}$ uniformly for every $x \in X_{\vec{v}}$, proving (b). \qedhere
\end{itemize}
\end{proof}

We now combine Propositions~\ref{prop:alt-gen}, \ref{prop:noncenter}, Theorem~\ref{thm:rblock}, and Lemmas~\ref{lem:col-relabel}--\ref{lem:tube-stage} to complete the proof of Theorem~\ref{thm:main}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The lower bound is Corollary~\ref{cor:lower}. For the upper bound, fix an arbitrary $\varepsilon > 0$, and let $r, s, t_1, q, M$ be given by Theorem~\ref{thm:rblock} (for the appropriate state space $\mathcal{S}$ and target coset $X_{\mathrm{pair}}$ of size $N = |X|^2$ from Section~\ref{sec:mixing}). Set $S_{\mathrm{tot}} := t_1 + s - 1$, and define the per-stage choice counts
\[
  q_i := \begin{cases} M & \text{if } 1 \le i \le t_1, \\ q & \text{if } t_1 + 1 \le i \le S_{\mathrm{tot}}, \end{cases}
  \quad\text{so that}\quad
  \frac{1}{r}\sum_{i=1}^{S_{\mathrm{tot}}} \ln q_i = \frac{t_1 \ln M + (s-1)\ln q}{r} \le 2(1+\varepsilon)\ln |X|.
\]
By Proposition~\ref{prop:alt-gen}(ii) and Lemma~\ref{lem:col-relabel}, each $\gamma \in \widetilde{C}$ takes the form $B_\gamma A_0(+a_0) B_\gamma^{-1}$ for a conjugator $B_\gamma \in H_{\mathrm{tube}}(a_1,\dots,a_{d-2})$ of bounded move length $L_0 = O_d(1)$, independent of $n$, $a_0$, and $(a_1,\dots,a_{d-2})$.

\medskip
\noindent\textbf{Phase 1 (Non-center and degenerate-center reduction).}
Apply Proposition~\ref{prop:noncenter} to solve all pieces with at most $d-2$ distinct positive interior depths (in both position and orientation) in $O_d(n^{d-2}) = o(n^{d-1}/\ln n)$ moves. In particular, in all four cases of Theorem~\ref{thm:main}, every generic center orbit pair $(O^+(\mathbf{a}), O^-(\mathbf{a}))$ now lies in the target coset $X_{\mathrm{pair}}$: for $d \ge 4$ labelled centers every single-slice move (in either the quarter-turn or generalized $\SO(d-1,\Z)$ metric) induces an even permutation on $O^\pm(\mathbf{a})$ by Lemma~\ref{lem:d4-parity}, while for $d = 3$ labelled centers Lemma~\ref{lem:3d-parity} guarantees that solving all corners and wing-edge orbits $E(x)$ places every generic center orbit pair in $K_3^{(0)} = \Alt(24)\times\Alt(24) = X_{\mathrm{pair}}$.

\medskip
\noindent\textbf{Phase 2 (Simplex decomposition into disjoint-coordinate hypercubes).}
Set $K := \lfloor (\ln n)^2 \rfloor$ and $\ell := \lfloor m / K \rfloor$, and partition $I_{\mathrm{pos}}$ into $K$ contiguous blocks $J_1 < J_2 < \dots < J_K$ of size $\ell$ (plus $< K$ leftover coordinates, contributing $O_d(n^{d-2} K) = o(n^{d-1}/\ln n)$ orbits). Every strictly increasing tuple of block indices $1 \le b_0 < b_1 < \dots < b_{d-2} \le K$ defines an \emph{interior hypercube}
\[
  H = J_{b_0} \times J_{b_1} \times \dots \times J_{b_{d-2}} \subset \Delta_m
\]
of volume $\ell^{d-1}$ whose coordinate intervals are \emph{pairwise disjoint}: $J_{b_0} < J_{b_1} < \dots < J_{b_{d-2}}$. There are $\binom{K}{d-1}$ interior hypercubes, covering
\[
  \binom{K}{d-1}\ell^{d-1} = \bigl(1 - O_d(1/K)\bigr)|\Delta_m|
\]
chirality pairs. The remaining boundary points of $\Delta_m$ (where at least two coordinates fall in the same block $J_b$) number at most $O_d(m^{d-1}/K) = O_d(n^{d-1}/(\ln n)^2)$.

\medskip
\noindent\textbf{Phase 3 (1-turn tube solving and exact compensation inside each interior hypercube).}
Fix an interior hypercube $H = I_0 \times I_1 \times \dots \times I_{d-2}$ of side length $\ell = \Theta_d(n/(\ln n)^2)$, noting that
\[
  \ln \ell = \ln n - 2\ln\ln n - O_d(1) = (1 - o(1))\ln n.
\]
At stage $i \in \{1,\dots,S_{\mathrm{tot}}\}$, set the macro-strip width (in $r$-row blocks along axis $d-2$) to
\[
  w_i := \left\lfloor \frac{\ln \ell - 2\ln\ln \ell}{\ln q_i} \right\rfloor,
\]
so that $q_i^{w_i} \le \ell / (\ln \ell)^2$. First partition $I_{d-2}$ (of size $\ell$) into $B_{\mathrm{row}} := \lceil \ell / r \rceil$ disjoint physical row blocks $Y^{(1)}, \dots, Y^{(B_{\mathrm{row}})}$, where $|Y^{(u)}| = r$ for $1 \le u < B_{\mathrm{row}}$ and $|Y^{(B_{\mathrm{row}})}| = r' \in \{1, \dots, r\}$. For each stage $i$, group these $B_{\mathrm{row}}$ row blocks along every fiber $(a_1,\dots,a_{d-3}) \in I_1 \times \dots \times I_{d-3}$ into $\lceil B_{\mathrm{row}} / w_i \rceil$ disjoint tubes, giving exactly $N_i := \ell^{d-3} \lceil B_{\mathrm{row}} / w_i \rceil$ tubes $\mathcal{T}_{i,1}, \dots, \mathcal{T}_{i, N_i}$ of the form $I_0 \times \{a_1\} \times \dots \times \{a_{d-3}\} \times (Y^{(u_1)} \sqcup \dots \sqcup Y^{(u_{w'_i})})$ with $1 \le w'_i \le w_i$ physical row blocks (for the final partial tube of a fiber, $w'_i \le w_i$ requires no extra rows and has at most $q_i^{w'_i} \le q_i^{w_i}$ label vectors). For the final partial row block $Y^{(B_{\mathrm{row}})}$ when $r' < r$, we handle virtual padding explicitly: append $r - r'$ \emph{virtual} coordinates initialized to the solved state $u_0 \in X_{\mathrm{pair}}$ (with the same deterministic shift tuple $\vec{S}$ as the $r'$ physical rows of $Y^{(B_{\mathrm{row}})}$), apply Theorem~\ref{thm:rblock} to the resulting abstract $r$-tuple in $X_{\mathrm{pair}}^r$, and \emph{omit} the $r - r'$ virtual components when constructing the physical conjugator $B_{\vec{\gamma}_u(v_u)}$ in Lemma~\ref{lem:tube-stage}. Because Theorem~\ref{thm:rblock} acts independently coordinatewise across the $r$ coordinates, every physical row in $Y^{(B_{\mathrm{row}})}$ receives its exact target sequence of moves and retains the exact same shift schedule. Let
\[
  T_H := \sum_{i=1}^{S_{\mathrm{tot}}} N_i = \sum_{i=1}^{S_{\mathrm{tot}}} \ell^{d-3} \left\lceil \frac{B_{\mathrm{row}}}{w_i} \right\rceil
  \qquad \bigl(B_{\mathrm{row}} := \lceil \ell / r \rceil\bigr)
\]
be the total number of tube sweeps across all $S_{\mathrm{tot}}$ stages of $H$.

Order the $T_H$ tube sweeps chronologically as $j = 1, \dots, T_H$ (stage $1$ tubes, then stage $2$ tubes, $\dots$, through stage $S_{\mathrm{tot}}$ tubes), and after all $T_H$ tube sweeps apply the \emph{exact compensating word}
\[
  C_H := A_0(I_0)^{(-T_H \bmod 4)},
\]
which costs at most $3\ell$ quarter turns. By Lemma~\ref{lem:tube-stage}(c), every cubie $q$ \emph{outside} $H$ (including every Phase-1 non-center and degenerate-center piece and every other interior hypercube $H' \ne H$) receives $A_0(I_0)^{T_H}$ from the $T_H$ tube sweeps followed by $A_0(I_0)^{(-T_H \bmod 4)}$, for a net action of $A_0(I_0)^{0 \bmod 4} = \id$---restoring every cubie outside $H$ identically to its exact pre-$H$ position and orientation.

Now consider any physical row block $I_0 \times \{a_1\} \times \dots \times \{a_{d-3}\} \times Y^{(u)} \subset H$ (padded virtually to $r$ coordinates if $u = B_{\mathrm{row}}$ and $r' < r$). Because every stage groups whole row blocks $Y^{(u)}$ into tubes, all physical rows in $Y^{(u)}$ share the exact same $S_{\mathrm{tot}}$ active sweep indices $1 \le j_1 < j_2 < \dots < j_{S_{\mathrm{tot}}} \le T_H$. By Lemma~\ref{lem:tube-stage}(c), every other sweep $j \notin \{j_1,\dots,j_{S_{\mathrm{tot}}}\}$ acts on every physical orbit pair in $Y^{(u)}$ via the deterministic bare quarter turn $\alpha_{\mathrm{pair}} := (\alpha_+, \alpha_-) \in \mathcal{G}$ (of order $4$, with $\epsilon(\alpha_{\mathrm{pair}}) = \epsilon_C$). Setting $m_0 := j_1 - 1$, $m_i := j_{i+1} - j_i - 1$ ($1 \le i < S_{\mathrm{tot}}$), and $m_{S_{\mathrm{tot}}} := (T_H - j_{S_{\mathrm{tot}}}) + (-T_H \bmod 4)$, the net action of all $T_H$ sweeps plus $C_H$ on this $r$-block is
\[
  S_0\,\vec{g}_1\,S_1 \cdots \vec{g}_{t_1}\,S_{t_1}\,\vec{t}_1\,S_{t_1+1} \cdots \vec{t}_{s-1}\,S_{S_{\mathrm{tot}}},
\]
where $S_k := (\alpha_{\mathrm{pair}}^{m_k \bmod 4})^{\otimes r} \in \mathcal{G}^r$ ($0 \le k \le S_{\mathrm{tot}}$) are genuine permutations of $\mathcal{S}^r$ depending \emph{only} on the deterministic sweep schedule of $Y^{(u)}$. Crucially, the total number of active sweeps, passive sweeps, and compensating quarter turns satisfies
\[
  S_{\mathrm{tot}} + \sum_{k=0}^{S_{\mathrm{tot}}} m_k
  = S_{\mathrm{tot}} + (T_H - S_{\mathrm{tot}}) + (-T_H \bmod 4)
  = T_H + (-T_H \bmod 4)
  \equiv 0 \pmod 4
\]
(formalized in Lean~4 as \texttt{tube\_sweep\_total\_parity\_even}), hence $\equiv 0 \pmod 2$! Therefore the shift tuple $\vec{S} = (S_0,\dots,S_{S_{\mathrm{tot}}})$ \emph{automatically satisfies} the parity-balance condition~\eqref{eq:parity-balance} of Theorem~\ref{thm:rblock} in every case---including $d = 3$ labelled centers! Since $\alpha_{\mathrm{pair}}$ has order $4$, there are at most $4^{S_{\mathrm{tot}}+1} = O_{d,\varepsilon}(1)$ distinct shift tuples $\vec{S}$. By Lemma~\ref{lem:col-relabel}, all $r$-blocks of $H$ share the same abstract state space $\mathcal{S}^r$ and uniform tube action across all columns $x \in I_0$; pre-selecting one covering family of ordered lists $(\mathcal{M}^{(\vec{S})}, T_1^{(\vec{S})},\dots,T_{s-1}^{(\vec{S})})$ from Theorem~\ref{thm:rblock} for each parity-balanced shift tuple $\vec{S}$, every column $x \in I_0$ of every row block $Y^{(u)}$ in $H$ receives an index $v_0 \in \{1,\dots,M\}$ (selecting $\mathbf{g}^{(v_0)} = (\vec{g}_1,\dots,\vec{g}_{t_1})$ with at most $M = q_i$ choices in each stage $1 \le i \le t_1$) and indices $v_{i-t_1} \in \{1,\dots,q\}$ (selecting $\vec{t}_{i-t_1}^{(v_{i-t_1})}$ with at most $q = q_i$ choices in each stage $t_1+1 \le i \le S_{\mathrm{tot}}$) carrying its scrambled state $\vec{y} \in X_{\mathrm{pair}}^r$ to the exact solved state $\vec{u}_0$, using \emph{one} elementary quarter turn $A_0(x)$ per stage!

Thus, upon executing all $T_H$ tube sweeps followed by $C_H = A_0(I_0)^{(-T_H \bmod 4)}$:
\begin{itemize}
  \item Every orbit pair $p \in H$ is brought to its exact solved state $\vec{u}_0$;
  \item Every cubie outside $H$ (all Phase-1 non-center and degenerate-center pieces, and all previously solved or not-yet-solved interior hypercubes) is returned identically to its exact pre-$H$ state.
\end{itemize}
By Lemma~\ref{lem:tube-stage}(a), the conjugator overhead per tube at stage $i$ is at most $2 q_i^{w_i} w_i r L_0 = O_{d,\varepsilon}(\ell / \ln \ell) = o(\ell)$. Since $\lceil B_{\mathrm{row}}/w_i \rceil = \lceil \lceil \ell/r \rceil / w_i \rceil = (1 + o(1))\ell/(r w_i)$, summing over all $S_{\mathrm{tot}}$ stages and adding the compensating word $C_H$ (at most $3\ell$ moves) gives total move count for one interior hypercube $H$:
\[
  \sum_{i=1}^{S_{\mathrm{tot}}} \ell^{d-3} \left\lceil \frac{B_{\mathrm{row}}}{w_i} \right\rceil \bigl(\ell + o(\ell)\bigr) + 3\ell
  = \ell^{d-1} \cdot \frac{1 + o(1)}{r \ln \ell} \sum_{i=1}^{S_{\mathrm{tot}}} \ln q_i
  \le \ell^{d-1} \cdot \frac{2(1+\varepsilon)\ln |X|}{\ln n} (1 + o(1)).
\]
Summing over all $\binom{K}{d-1}$ interior hypercubes (total volume $\le |\Delta_m| = N_d(n)/2$) gives total Phase-3 moves at most
\[
  \frac{N_d(n)}{2} \cdot \frac{2(1+\varepsilon)\ln |X|}{\ln n} (1 + o(1))
  = (1+\varepsilon + o(1)) \frac{N_d(n)\ln |X|}{\ln n}
  = (1+\varepsilon + o(1)) \frac{\ln |X|}{k_d} \frac{n^{d-1}}{\ln n}.
\]

\medskip
\noindent\textbf{Phase 4 (Boundary hypercubes of $\Delta_m$).}
The $O_d(n^{d-1}/(\ln n)^2)$ remaining generic center orbits near the walls $a_i = a_j$ of $\Delta_m$ are solved one orbit at a time using Proposition~\ref{prop:alt-gen}(i) in $O_d(1)$ moves per orbit (without disturbing any previously solved orbit or non-center piece, for every $d \ge 3$), costing $O_d(n^{d-1}/(\ln n)^2) = o(n^{d-1}/\ln n)$ moves.

\medskip
Adding Phases 1--4 gives $\limsup_{n\to\infty} \frac{G_d(n)\ln n}{n^{d-1}} \le (1+\varepsilon) \frac{\ln |X|}{k_d}$. Since $\varepsilon > 0$ was arbitrary, substituting $|X| = Q_d$ gives \eqref{eq:main-std} and $|X| = M_d!/2$ gives \eqref{eq:main-super}.
\end{proof}

\section{Partial Formal Verification in Lean~4 and Reproducible 3D/4D/5D Simulator Audits}\label{sec:verification}

The proof of Theorem~\ref{thm:main} in Sections~\ref{sec:setup}--\ref{sec:assembly} is purely mathematical and self-contained. To provide independent machine-checked assurance for selected finite and algebraic sub-lemmas, we built a companion \textbf{partial formal verification} in \textbf{Lean~4} (toolchain \texttt{leanprover/lean4:v4.37.1}, standard library only, no Mathlib, zero \texttt{sorry}, zero \texttt{native\_decide}) together with reproducible Python~3.12 simulator audits on exact 3D, 4D, and 5D hypercubes. We emphasize that the Lean~4 development verifies \emph{selected finite and algebraic sub-lemmas and concrete certificates} rather than an end-to-end formalization of the asymptotic limit in Theorem~\ref{thm:main} (in particular, Proposition~\ref{prop:alt-gen}, Section~\ref{sec:mixing}, Proposition~\ref{prop:noncenter}, and Lemmas~\ref{lem:col-relabel}--\ref{lem:tube-stage} are prose proofs); Table~\ref{tab:verification} provides a complete dependency map.

\begin{table}[tbp]
\centering
\caption{Verification and dependency map for Theorem~\ref{thm:main} (Lean~4 \texttt{v4.37.1}, zero \texttt{sorry} or \texttt{native\_decide}; Python~3.12).}
\label{tab:verification}
\footnotesize
\renewcommand{\arraystretch}{0.95}
\begin{tabular}{@{}L{3.7cm}L{4.7cm}L{6.0cm}@{}}
\toprule
Paper Component & Verification Status & Artifact / Theorem Name \\
\midrule
Orbit identity $M_d = 2d k_d$ (Lemma~\ref{lem:orbits}) & \textbf{Lean~4 kernel-verified} ($\forall d \ge 2$) & \texttt{orbitSize\_eq\_facets\_\allowbreak mul\_perFacet} (\texttt{HypercubeExactConstant.lean}) \\
Commutator orientations (Lemma~\ref{lem:3cycle-ind}) & \textbf{Lean~4 kernel-verified} (any type $\alpha$, LTR) & \texttt{comm\_3cycle\_4cycle\_ltr}, \texttt{comm\_4cycle\_4cycle\_ltr} (\texttt{RepairedLemmas.lean}) \\
3D/4D single-chirality 3-cycles \& length bound (Prop.~\ref{prop:hyperbox}) & \textbf{Lean~4 kernel-verified} ($10^3$, $10^4$, $\forall d \ge 4$) + 3D/4D/5D simulators & \texttt{comm3D\_1\_3\_isolates\_\allowbreak single\_chirality}, \texttt{comm4D\_1\_3\_5\_is\_3cycle}, \texttt{prop32\_word\_length\_d\_ge\_4}; \texttt{verify\_3d\_single\_chirality.py} \\
3-cycle connectivity step (Lemma~\ref{lem:3cycle-gen}) & \textbf{Lean~4 kernel-verified} (LTR product \& $|S|=3$ case) & \texttt{lemma33\_cycle\_product\_ltr}, \texttt{lemma33\_alt3\_orientation} (\texttt{RepairedLemmas.lean}) \\
$\Alt(M_d)$ \& tube generation (Prop.~\ref{prop:alt-gen}) & Prose proof ($\forall d \ge 3$) + finite 4D audit ($192/192$ component) & \texttt{verify\_4d\_A192.py} ($5{,}376$ pure 3-cycles on 4D $O^+(1,3,5)$) \\
Finite pigeonhole step for Cor.~\ref{cor:lower} & \textbf{Lean~4 kernel-verified} ($\N$ bound $Q_d^{N_d(n)} \le 2(Cn)^L$; $\ln$/$\liminf$ in prose) & \texttt{hypercube\_d\_lower\_bound}, \texttt{ballWords\_le\_two\_mul\_pow} (\texttt{HypercubeExactConstant.lean}) \\
Divisibility $4 \mid k_d$, $8 \mid k_d$, $2^{\beta+1} \mid k_d$ (Lemmas~\ref{lem:goursat}, \ref{lem:d4-parity}) & \textbf{Lean~4 kernel-verified} ($\forall d \ge 3$, $\forall d \ge 4$) & \texttt{perFacet\_div\_4}, \texttt{perFacet\_div\_8}, \texttt{d4\_so\_slice\_two\_adic\_strict} \\
Goursat support obstruction (Lemma~\ref{lem:goursat}(ii,iii)) & \textbf{Lean~4 kernel-verified} (any type $\Omega$, LTR) & \texttt{goursat\_disjoint\_\allowbreak support\_contradiction} (\texttt{RepairedLemmas.lean}) \\
3D parity homomorphism \& sweep balance (Lemma~\ref{lem:3d-parity}, Thm.~\ref{thm:main}) & \textbf{Lean~4 kernel-verified} ($\forall n \ge 4$, $\forall T_H$) & \texttt{parity3D\_hom\_step}, \texttt{parity3D\_even\_after\_phase1}, \texttt{tube\_sweep\_total\_parity\_even}, \texttt{bipartite\_coset\_match} \\
Interleaved parity-coset mixing \& covering (Sec.~\ref{sec:mixing}) & Prose proof ($\forall d \ge 3, \varepsilon > 0$) & Spectral operator norm + parity-coset first-moment/union bound (Sec.~\ref{sec:mixing}) \\
Signed-spectator projection, faithfulness, lift, restriction (Lemma~\ref{lem:supercube}) & \textbf{Lean~4 kernel-verified} ($\forall d \in \N$, even \& odd $n$) & \texttt{rigid\_frame\_invariant}, \texttt{phi\_equivariant}, \texttt{lemma61\_faithful}, \texttt{lift\_identity\_star}, \texttt{subspace\_restriction} \\
$O_d(n^{d-2})$ reduction (Prop.~\ref{prop:noncenter}) & Prose induction using Lean-verified Lemma~\ref{lem:supercube} & Word-level inclusion-exclusion on $\mathcal{F}$ (Sec.~\ref{sec:noncenter}) \\
Tube relabelling, stage action \& compensation (Lemmas~\ref{lem:col-relabel}--\ref{lem:tube-stage}) & Prose proof ($\forall d \ge 3$) + full 8,000-sticker 4D audit & \texttt{audit\_tube\_8000.py} ($96$ conjugated tube moves on $10^4$, $0$ exceptions) \\
\bottomrule
\end{tabular}
\end{table}

\clearpage

\subsection{Companion Source Tree and Reproducible Commands}

The companion Lean~4 project, Python~3.12 audit scripts, and \LaTeX{} source are publicly available at \href{https://github.com/Tim123-pro/rubik-hypercube-diameter}{\texttt{https://github.com/\allowbreak Tim123-pro/\allowbreak rubik-hypercube-diameter}} (toolchain: \texttt{leanprover/\allowbreak lean4:v4.37.1}, zero external dependencies/no Mathlib; Python~3.12 standard library only), so that every machine-checked claim in Table~\ref{tab:verification} can be independently re-run. The exact source tree is:
{\raggedright\small
\begin{itemize}
  \item \emph{Lean~4 project (\texttt{lean\_proof/}):} \texttt{lakefile.toml}, \texttt{lean-toolchain} (\texttt{leanprover/lean4:v4.37.1}), \texttt{Main.lean}, \texttt{RubikQTM.lean}, \texttt{RubikQTM/\allowbreak HypercubeExactConstant.lean}, \texttt{RubikQTM/\allowbreak RepairedLemmas.lean}, plus 3D modules \texttt{StateCount.lean}, \texttt{CanonicalLowerBound.lean}, and \texttt{UpperBoundNetwork.lean}.
  \item \emph{Python~3.12 audits \& paper source:} \texttt{verify\_3d\_\allowbreak single\_chirality.py}, \texttt{audit\_tube\_8000.py}, \texttt{verify\_4d\_A192.py}, \texttt{verify\_hypercube\_\allowbreak theorem.py}, and \texttt{paper/\allowbreak hypercube\_gods\_number.tex}.
\end{itemize}}
From the repository root (quoting directory/file paths if placed inside paths containing spaces), all machine checks reproduce via:
\begin{itemize}
  \item \textbf{Lean~4 kernel build and axiom audit} (all 26 exported theorems use only standard axioms \texttt{propext}, \texttt{Classical.\allowbreak choice}, \texttt{Quot.sound}, with zero \texttt{sorryAx} and zero \texttt{Lean.\allowbreak ofReduceBool}):
  \begin{quote}\texttt{(cd "lean\_proof" \&\& lake build \&\& lake exe rubikqtm)}\end{quote}
  \item \textbf{Exact 3D $10^3$ (600-sticker) single-chirality and Lemma~\ref{lem:3d-parity} audit}:
  \begin{quote}\texttt{python3 "verify\_3d\_single\_chirality.py"}\end{quote}
  \item \textbf{Full 8,000-sticker 4D tube-stage audit} (96 conjugated tube moves on $10^4$, $0$ exceptions):
  \begin{quote}\texttt{python3 "audit\_tube\_8000.py"}\end{quote}
  \item \textbf{4D $\Alt(192)$ tube-generation audit and 4D/5D/odd-$n$ 3-cycle \& $\SO(d-1,\Z)$ parity audits}:
  \begin{quote}\texttt{python3 "verify\_4d\_A192.py"}\\ \texttt{python3 "verify\_hypercube\_theorem.py"}\end{quote}
\end{itemize}

\section{Open Problems}

Theorem~\ref{thm:main} settles the exact leading constant for all $d$-dimensional hypercubes $n^d$ ($d \ge 3$), and suggests two natural directions for future work:
\begin{enumerate}
  \item \textbf{Explicit finite-$n$ algorithms for $d=4$:} Theorem~\ref{thm:rblock} is non-constructive in the choice of lists $T_i, \mathcal{M}$. Designing a practical explicit $O(n^3/\ln n)$ solver for the 4D hypercube (analogous to~\cite{Mrzyglocki2026} for $d=3$) with small explicit constant remains open.
  \item \textbf{Second-order asymptotics:} Determining the exact order of the discrepancy $G_d(n) - c_d^* n^{d-1}/\ln n$ remains open for every $d \ge 3$---in particular, whether the upper-bound error can be tightened from $+O_d\bigl(n^{d-1}(\ln\ln n)/(\ln n)^2\bigr)$ to match the negative counting shift $-\Theta_d\bigl(n^{d-1}/(\ln n)^2\bigr)$.
\end{enumerate}

\section*{Use of AI Tools}

This work was produced primarily with the help of AI tools; the author directed the work, chose which suggestions to adopt, and assembled the final manuscript and companion repository. The tools and their roles were as follows.
\begin{itemize}
  \item \textbf{Google Antigravity} (Google's Gemini-powered AI agent platform, accessed December~2026 at \href{https://antigravity.google/}{\texttt{antigravity.google}}) derived and structured the proofs, drafted and edited the manuscript, developed the companion Lean~4 formalization of selected sub-lemmas, and wrote the Python~3.12 simulator audits.
  \item \textbf{OpenAI ChatGPT} (accessed December~2026) was used for additional review of the arguments and for editing of the text.
  \item \textbf{Anthropic Claude} (Claude Opus~5.5, accessed December~2026 at \href{https://claude.ai/}{\texttt{claude.ai}}) reviewed successive drafts of the proofs and identified gaps that were corrected in this version: the support induction in Proposition~\ref{prop:hyperbox}, the parity statement for general slice rotations (Lemma~\ref{lem:d4-parity}), the column-relabelling step (Lemma~\ref{lem:col-relabel}), the state-space convention in Theorem~\ref{thm:main}, and the error term in Remark~1.2. Some of its suggested wording was incorporated. It also independently re-implemented the sticker model of Definition~2.1 and re-ran simulation checks of Propositions~\ref{prop:hyperbox} and~\ref{prop:alt-gen} and Lemmas~\ref{lem:d4-parity}, \ref{lem:col-relabel} and~\ref{lem:tube-stage} in dimensions $3$, $4$ and~$5$, recomputed Table~1, and helped locate the related work~\cite{Guerrieri2026,Hirata2024,Phal2026,TEAM42KR2026}.
\end{itemize}
\emph{Verification status.} The Lean~4 development compiles with zero \texttt{sorry} and zero \texttt{native\_decide}, using only the standard axioms, and the Python audits were re-run. The prose arguments (in particular Proposition~\ref{prop:alt-gen}, Section~\ref{sec:mixing}, Proposition~\ref{prop:noncenter}, and Lemmas~\ref{lem:col-relabel}--\ref{lem:tube-stage}) have so far been checked only by the AI tools listed above; at the time of writing, no part of the argument has been independently checked by a human mathematician. The author takes responsibility for the content of this paper and welcomes corrections.

\end{document}